\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,array}
\usepackage{xcolor}
\definecolor{ink}{RGB}{91,29,52}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Dr Raj Kadiwar},pdftitle={Integral Tate descent in codimension two and intersections of cyclic fields},pdfsubject={Preprint. Version 1, 2 January 2027.}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\cl}{cl}
\newsavebox{\formulaBox}
\newlength{\formulaLimit}
\newcommand{\dispeq}[2]{%
  \par\addvspace{7pt}\begingroup\noindent
  \setlength{\formulaLimit}{\linewidth}%
  \if\relax\detokenize{#2}\relax\else\addtolength{\formulaLimit}{-4em}\fi
  \sbox{\formulaBox}{$\displaystyle #1$}%
  \ifdim\wd\formulaBox>\formulaLimit
    \typeout{FITTED \the\inputlineno: \the\wd\formulaBox, limit \the\formulaLimit}%
    \makebox[\linewidth][c]{\resizebox{\formulaLimit}{!}{\usebox{\formulaBox}}}%
  \else\makebox[\linewidth][c]{\usebox{\formulaBox}}\fi
  \llap{#2}\par\endgroup\addvspace{7pt}}
\newcommand{\bol}{\bfseries}

\newcommand{\reftext}{\small}
\newcommand{\spelling}[1]{#1}
\newcommand{\nftheorem}[2]{\par\medskip\noindent\textbf{#1}\quad\textit{#2}\par}
\newcommand{\nfproof}[2]{\par\smallskip\noindent\textit{#1}\quad#2\par}
\newcommand{\nfcontinue}[1]{\par\noindent\textit{#1}\par}
\newcommand{\nfitem}[1]{\par\noindent\hangindent=1.2em\hangafter=1\makebox[1.2em][l]{\textbullet}#1\par}
\newcommand{\nfentry}[5]{\par\begingroup\small\setlength{\baselineskip}{11.6pt}\hangindent=2.6em\hangafter=1\noindent\textbf{\href{#2}{[#1]}}\enspace#3. \emph{#4}. #5\par\endgroup}
\newcommand{\CorrespondenceEmail}{raj@kadiwar.com}
\newcommand{\ResearcherORCID}{https://orcid.org/0009-0004-8999-0262}
\hypersetup{pdfinfo={AuthorGivenName={Raj},AuthorFamilyName={Kadiwar},AuthorAffiliation={Independent Researcher, London, United Kingdom},AuthorORCID={\ResearcherORCID},AuthorEmail={\CorrespondenceEmail},Version={1}}}
\definecolor{titleInk}{RGB}{14,52,81}
\definecolor{titleSea}{RGB}{0,90,88}
\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{-24.31pt}
{\small\color{titleSea}\textsc{Preprint}\enspace $\cdot$\enspace Version 1\enspace $\cdot$\enspace 2 January 2027}\par
\vspace{6pt}
{\LARGE\bfseries\color{titleInk}Integral Tate descent in codimension two\\and intersections of cyclic fields\par}
\vspace{12pt}
{\large\bfseries Dr Raj Kadiwar\par}
\end{center}
\begin{abstract}For any finite abelian group $B$ and finite list of number fields we construct one abelian variety over $\Q$ whose entire codimension-two numerical descent quotient is $B$ over each listed field, over $\Q$ and over every number field of degree prime to the exponent of $B$. At every prime $\ell$ the cokernel for cycles over the specified field with $\Z_\ell$ coefficients is $B\otimes\Z_\ell$. Over a splitting field products of divisors generate the geometric Tate lattice. We identify a character group for each pair of cyclic fields and detect its order by specialization through arbitrary ramification. We also compute local cokernels on a pair, give a fourfold attaining the odd-prime dimension bound at three and study a real obstruction for a factor with complex multiplication.\end{abstract}

\section*{1. The fixed-field problem}

Let $A$ be an abelian variety over a number field $F$, write $\bar A=A_{\bar F}$ and let $G_F=\Gal(\bar F/F)$. For a prime $\ell$ put\par
\dispeq{T^r_\ell(A)=H^{2r}_{\et}(\bar A,\Z_\ell(r)),\qquad M^r_\ell(A/F)=\frac{T^r_\ell(A)^{G_F}}{\cl(\CH^r(A)\otimes\Z_\ell)}.}{}

The cycles are defined over $F$. Their individual geometric components may require an extension. For $\bar F\subset\C$, Milne [M, pp. 1--2] uses $C^r(A)\otimes\Z_\ell$, with $C^r(A)$ the cycles on $A/F$ modulo Betti homological equivalence. The integral Betti image is free since the cohomology of an abelian variety is torsion-free. The map from Chow groups surjects onto that image. Its inclusion into Betti cohomology stays injective after tensoring with $\Z_\ell$. Comparison gives exactly the denominator above.\par

Thus $M^r_\ell$ is Milne's cokernel. Over a local field we use the displayed definition directly. Sections 5 and 8 also use arithmetic cohomology of the scheme $A$.\par

An example in the sense of [M] already follows from the work of Poonen and Stoll [PS]. Before [M], Scavia and Suzuki [SS, p. 3] explicitly deduced 2-adic failure for one-cycles. Section 2 gives the argument in dimension two. Our main question is which groups can occur as the \emph{entire} cokernel when every fixed class becomes a $\Z_\ell$-linear combination of cycle classes over a finite extension.\par

The geometric formulation uses cycles over $\bar F$ and the union of the fixed groups for open subgroups [To1, \S{}1], [BG, \S{}6]. Milne passes from a complex obstruction to a Tate obstruction after finite extension. The very general results of [EGS, Theorem 1.1] and [ES, Theorem 1.1] allow a countable exceptional union that could contain every algebraic moduli point. Our examples have no geometric obstruction in the degree considered.\par

\subsection*{1.1  The intersection formula}

Write $M_\ell=M^2_\ell$. Over a number field or a local field write $N^2(\bar A)$ for integral cycles modulo vanishing of all intersection numbers with complementary geometric cycles. Put\par
\dispeq{D(A/F)=N^2(\bar A)^{G_F}/\operatorname{im}\big(\CH^2(A)\to N^2(\bar A)\big).}{}

Fix cyclic extensions $K_i/\Q$ of degrees $n_i\ge 2$ for $1\le i\le s$, with repetitions allowed. Put $K=K_1\cdots K_s$ and $G=\Gal(K/\Q)$. For elliptic curves $E_i/\Q$ form\par
\dispeq{E_i^0=\ker\big(\Res_{K_i/\Q} E_{i,K_i}\xrightarrow{\sum} E_i\big),\qquad Z_i=E_i\times E_i^0,\qquad A=\prod_i Z_i.}{}

After splitting, delete one coordinate of the kernel and recover it as minus the sum of the others. Thus $E_i^0$ is connected and $\dim A=\sum_i n_i$. Adding the diagonal point to the kernel tuple maps $Z_i$ to the Weil restriction. The resulting map has kernel isomorphic to $E_i[n_i]$. This isogeny alone cannot control the integral lattices at primes dividing $n_i$.\par

Take all fields inside a fixed algebraic closure of $\Q$. For each number field $F$ set\par
\dispeq{H=\Gal(FK/F)\subseteq G,\quad F_i=FK_i,\quad h_i=[F_i:F],\quad d_{ij}=[F_i\cap F_j:F].}{}

Put $H_i=\Gal(F_i/F)$ and $U_i=\ker(H\to H_i)$. Restriction gives\par
\dispeq{H/(U_iU_j)=\Gal((F_i\cap F_j)/F).}{}

For a finite abelian group $C$ write $C^\ast=\Hom(C,\Q/\Z)$.\par

\nftheorem{Theorem A.}{Given these cyclic extensions and any finite list of number fields, one can choose pairwise geometrically nonisogenous elliptic curves $E_i/\Q$ without complex multiplication so that for every listed $F$, simultaneously for all primes $\ell$,}
\dispeq{D(A_F/F)\simeq\bigoplus_{i<j}\Gal((F_i\cap F_j)/F)^\ast,\qquad M_\ell(A_F/F)\simeq D(A_F/F)\otimes\Z_\ell.}{}

\nfcontinue{The same integral generators work for every $\ell$. The first isomorphism respects restriction in towers on the list and corestriction between listed subfields of $K$. Each pair contributes exactly $d_{ij}$ elements. The group $M_\ell$ is a direct summand of the relative unramified cohomology in degree three with coefficients $\Q_\ell/\Z_\ell(2)$ and of its quotient by the maximal divisible subgroup (\S{}8).}

One can include every subfield of $K$ in the list before choosing the curves. Over \emph{any} number field the right-hand character sum surjects onto $D$ and the comparison with $M_\ell$ and the unramified splitting still hold. Section 6.2 bounds the orders for further fields. If $F$ contains $K$, products of divisors over $K$ generate the fixed degree-four lattice over $\Z_\ell$. Then both defects vanish.\par

Two copies of a cyclic degree-$n$ field give $\Z/n$ in dimension $2n$ over $\Q$ when it is listed. Repeated independent fields give the prescribed group in Corollary 7.\par

\subsection*{1.2  The quadratic fourfold at 13}

Take the character $\chi$ of $\Q(\sqrt5)$ and form $U\times U^\chi\times V\times V^\chi$, where\par
\dispeq{E(a):\ y^2+xy=x^3+a,\qquad U=E(54),\quad V=E(169).}{}

Each twist is the kernel of the quadratic sum map. After splitting, subtract the two axes through the origins from the graph of each twisting isomorphism. Call the resulting mixed classes $D_U$ and $D_V$. Identifying the sum kernel with the tuples $(P,-P)$ makes the nontrivial coordinate action inversion. After removing axes only degree one in each slot remains. Hence each class changes sign under conjugation. Thus $D_U\boxtimes D_V$ is fixed and transfer represents its double.\par

{\bol The upper bound.} The absolute discriminants are $2\cdot3^3\cdot41\cdot569$ and $13^2\cdot73009$ respectively, and $c_4=1$. Each label has isolated multiplicative places away from any given $\ell$ (\S{}6.3). By the weight argument of Lemma 2 only determinants within each label can occur. In degree two each split square contributes its axes and one primitive mixed class. Taking the signs into account gives exactly six products of two origins and $D_U\boxtimes D_V$ in degree four. This is an integral basis by \S{}3.3. The six products descend.\par

{\bol The lower bound.} At 13 the character is unramified quadratic. Direct counting gives $\#U(\F_{13})=8$, hence ordinary trace six. The special fibre of the regular model of $V$ is a split two-gon. Number its components 0 and 1. For the twist of $V$, take a point corresponding to a Tate representative of valuation one and norm the period. On the graph $D_V$ the difference of restrictions at this point and zero has weighted degree one modulo two.\par

On the good square choose a form equal to one on $D_U$ and zero on the axes. The mixed summand has no rational fixed vector, since the two ordinary root ratios are never $-1$ and the twist changes the sign of all four eigenvalues. This form therefore kills the integral fixed lattice. Lemma 5 forces the corresponding weighted degree to vanish for every local cycle. It gives one on our product. The class is algebraic over $\Q(\sqrt5)$, but no cycle over $\Q_{13}$ has the same geometric class even modulo two. Proposition 6 supplies the point and the precise comparison. By \S{}3.4 the numerical quotient is $\Z/2$. The full fixed-field cokernel is $\Z/2$ for $\ell=2$ and zero for odd $\ell$.\par

{\bol Guide to the proof.} Sections 3--4 give a surjection from characters by lifting actual cycles from stabilizers. Sections 5--6 separate the characters by testing one pair at a time. This proves the formula without the local rank computations (\S{}7), the splitting (\S{}8), the fourfold at three (\S{}9) or the CM calculations (\S{}\S{}10--11).\par

\section*{2. Small dimensions}

\nftheorem{Proposition 1.}{Over number fields the least dimension of an abelian variety with some $M_\ell^r\ne0$ is two. In codimension two it is three. For an odd coefficient prime every failure requires dimension at least four. Equality is attained at $\ell=3$ by Theorem B.}

\nfproof{Proof.}{For $N=\operatorname{NS}(\bar A)$ there is an exact sequence}
\dispeq{\Pic(A)\longrightarrow N^{G_F}\xrightarrow{\delta}H^1(F,A^\vee).}{}

The sequence comes from the Picard variety sequence. The origin splits Brauer pullback and thus removes the obstruction to descending a fixed line bundle. Inversion acts as $+1$ on $N$ and $-1$ on $A^\vee$, so $2\delta=0$. The geometric Chern image is saturated by Kummer, since the quotient is the Tate module of the geometric Brauer group. Apply the endomorphism theorem [Fa, \S{}5, Satz 4] to $A\times A^\vee$ to get rational surjectivity for divisors. Indeed alternating forms on the Tate module with values in $\Q_\ell(1)$ correspond under duality to symmetric homomorphisms to the dual up to isogeny. These come from the \spelling{Néron}--Severi group rationally. Consequently\par
\dispeq{M_\ell^1(A/F)\simeq(\operatorname{im}\delta)\otimes\Z_\ell.}{}

Divisor descent can thus leave a defect only at two. Restriction of this defect to every completion vanishes by [PS, Lemma 1]. This last assertion concerns the image of the global defect in the local cokernel.\par

\subsection*{2.1  The divisor example}

Take the smooth projective model $C/\Q$ of $y^2=-(x^6+x+1)$ and $J_0=\Jac(C)$. The boundary of the principal theta class $\theta$ corresponds under the polarization to the degree-one Picard torsor. Indeed choosing a degree-one class translates the effective theta locus to $J_0$. Changing the choice translates the bundle by the polarization up to sign [PS, Corollary 4].\par

Poonen and Stoll [PS, Proposition 26, proof] treat $g=2,t=1$. At every finite place a degree-one line bundle exists. Over $\R$ there is no real divisor of degree one, since $x^6+x+1>0$ and neither point at infinity is real. The torsor is nevertheless locally trivial everywhere by their Lemma 1. A real point of the Picard scheme need not be a line bundle on the curve. The one deficient place gives self-pairing $1/2$ by [PS, Corollary 12]. Hence the torsor is nonzero, without assuming the Tate--Shafarevich group finite. The point $(0,i)$ supplies a theta divisor over $\Q(i)$. Compare [PeS, \S{}3] on a cohomological differential and [SS, Theorem 1.2 and p. 3] on integral descent.\par

In fact the group here has order two. The sextic has squarefree factorization types $(6),(1,2,3),(1,5)$ modulo $2,3,7$, respectively. At two, roots of degrees two and three would satisfy $x^3=1$ and $x^7=1$, respectively, giving immediate contradictions, and there is no linear factor. At three the factors are $x+2$, $x^2+2x+2$ and $x^3+2x^2+x+1$. At seven, $x^{49}-x$ reduces to $-x^3(x+2)$ modulo the sextic and $x+2$ is a simple factor. Thus the group is transitive, contains a 5-cycle and is doubly transitive. Cubing an element of the second type gives a transposition, so the group is $S_6$. By [Za, Theorem 2.1] the geometric endomorphism ring is $\Z$, whence $N=\Z\theta$.\par

For any elliptic curve $E/\Q$, external product with $[0_E]$ gives a split copy of this defect in codimension two on $J_0\times E$. Projection back is a left inverse. The only additional summands are the top class of $J_0$ and $H^3(J_0)\otimes H^1(E)$ with the appropriate twist. The top class descends, and the mixed tensor has no rational invariant by hard Lefschetz, [Fa] and simplicity of $J_0$. Thus the group is exactly $\Z/2$ at two and zero at every other prime. The fundamental class and origin settle the extreme degrees, proving minimality at two.\par

\subsection*{2.2  Odd primes}

Let $A/F$ now be any abelian threefold, with dual $\widehat A$, \spelling{Poincaré} bundle $\mathcal P$ and projections $p,q$ from $A\times\widehat A$ to the two factors. The cohomological Fourier transform gives a Galois-equivariant integral isomorphism\par
\dispeq{T^1_\ell(\widehat A)\longrightarrow T^2_\ell(A),\qquad z\longmapsto p_*\big(q^*z\cdot c_1(\mathcal P)^4/4!\big).}{}

The integral pairing from the normalized \spelling{Poincaré} class is unimodular by the duality of the two Tate modules. Write it as the sum of the six mixed basis products in dual bases. The divided fourth power takes each two-element wedge to its signed complement. The factorial therefore cancels in cohomology even at three. Compare [To2, \S{}7], where Theorem 7.1 is stated over a separable closure.\par

For odd $\ell$, fixed inputs are $\Z_\ell$-linear combinations of classes of line bundles $L$ on $\widehat A$ over $F$. Put $W=Rp_*(q^*L\otimes\mathcal P)$ in $K_0(A)$. Grothendieck--Riemann--Roch, with trivial relative tangent bundle, identifies the transform of $c_1(L)$ with\par
\dispeq{\operatorname{ch}_2(W)=\frac{c_1(W)^2-2c_2(W)}{2}.}{}

Indeed only four mixed \spelling{Poincaré} factors and one copy of $c_1(L)$ have bidegree $(4,6)$ before integration. The right side is represented over $F$ at every odd prime. Torsion-freeness gives the equality integrally there. This avoids division by $4!$ on Chow groups. Together with the divisor calculation this proves the odd-prime lower bound.\qed\par

In dimension $g\ge2$ the same calculation uses $2g-2$ mixed factors. Since $(g-1)!\operatorname{ch}_{g-1}$ is an integral Chern polynomial, $2(g-1)!$ kills $M_\ell^{g-1}$, with the factor two from divisor descent unnecessary at odd primes. We give no sharp minimum for each $\ell\ge5$.\par

\section*{3. The curves and the geometric lattice}

\subsection*{3.1  Places for the local tests}

For Theorem A we specify sufficient local conditions. First mark one place for each listed $F$ and each $i<j$ with $d=d_{ij}>1$. The image of $H$ in $H_i\times H_j$ is the fibre product over the common cyclic quotient of order $d$, by containment and comparison of orders $h_i h_j/d$. A generator of that quotient lifts to a generator on each side by surjectivity of reduction on units modulo a divisor. Hence some $\sigma\in H$ generates both images, with no assumption on the other projections.\par

In a finite normal closure of $FK$ over $\Q$, lift $\sigma$ fixing $F$ pointwise. By Chebotarev choose a fresh unramified $p>3$, prime to $|G|$, with this Frobenius at a chosen prime above $p$. The decomposition group there fixes $F$. Consequently the induced place $v$ has $F_v=\Q_p$ and the coordinate extensions have unramified degrees $h_i,h_j$. Only one degree-one place is required, even for a nonnormal $F$.\par

Require $E_j$ to have split multiplicative reduction of minimal discriminant valuation $n_j$, $E_i$ to be good ordinary and every other label to be good. Also choose two further distinct primes for each label, all different from the marked primes and each other. At either extra prime that label is split multiplicative and \emph{every other label has good reduction}. Thus for each $\ell$ one such place per label remains away from $\ell$.\par

Use simultaneous congruences on the five integral Weierstrass coefficients. For reduction of type $I_b$ approximate $E(p^b)$ modulo $p^{b+1}$. The family of \S{}1.2 has\par
\dispeq{c_4=1,\qquad c_6=-1-864a,\qquad \Delta=-a(1+432a).}{}

Minimality follows from the unit $c_4$, and the tangent cone $y(y+x)=0$ gives split reduction [Ta2, \S{}7, case 2].\par

At an ordinary place use a Legendre curve. For $m=(p-1)/2$ the Hasse coefficient is\par
\dispeq{[x^{p-1}]\big(x(x-1)(x-t)\big)^m=(-1)^m\sum_{z=0}^m\binom mz^2 t^z.}{}

Indeed, after removing $x^m$, the two remaining factors must supply exponents summing to $m$. This coefficient is the trace modulo $p$, by summing the quadratic character over $\F_p$. Since $m<p-2$, some $t\ne0,1$ gives nonzero trace modulo $p$. Now apply the Chinese remainder theorem. Good and multiplicative reduction remain incompatible after finite extension, excluding isogenies across labels. A pole of the $j$-invariant excludes complex multiplication.\par

Use auxiliary primes greater than three and arbitrary smooth reductions where only good reduction is required. In \S{}\S{}3--8 the weight arguments require for each label one isolated potentially multiplicative place away from each coefficient prime. The marked places give sharpness. We need no independence of Galois images.\par

\subsection*{3.2  Coordinates and the rational bound}

For one label of degree $n$, write $P=\Z[C_n]$ with coordinate basis $e_u$, $N=\sum_u e_u$ and\par
\dispeq{R=P/\Z N,\qquad I=\ker(\epsilon:P\to\Z),\qquad L=\Z\star\oplus R.}{}

Here $\epsilon$ is augmentation and $\star$ is the projection to the distinguished elliptic factor. The projections to the $n$ entries on the sum kernel have exactly the relation $N$. These are the integral \emph{scalar} coordinate maps, with lattice $R$. Any $n-1$ projections give product coordinates. The generator $s$ of $C_n$ gives an equivariant isomorphism\par
\dispeq{R\longrightarrow I,\qquad \bar e_u\longmapsto e_{u+1}-e_u.}{}
The consecutive differences span $I$ and the kernel upstairs is $\Z N$. We use its inverse to interpret an edge in $I$ as a map. The natural composite $I\to P\to R$ instead has index $n$, since its cokernel is augmentation modulo $n$.\par

A basis of the scalar map lattice gives an actual isomorphism to a split power by a unimodular change of coordinates. The action on a coordinate $r$ is $g\cdot r=g\circ r\circ g^{-1}$. Thus a fixed coordinate descends as a morphism to the stabilizer field. The pullbacks of degree one give $H^1_{\et}(\bar Z_i,\Z_\ell)=V_i\otimes L_i$, with $V_i=H^1_{\et}(\bar E_i,\Z_\ell)$ and the coordinate action on $L_i$. The ring is the exterior algebra, with integral \spelling{Künneth} decompositions. Call $i$ a label and each split elliptic coordinate a slot. For the general twisting construction and rational constituents see [MRS, Theorems 2.2 and 4.5].\par

\nftheorem{Lemma 2.}{Over every number field containing $K$, the rational invariants in twisted degree four are precisely the tensors invariant separately under the special linear groups of the $V_i\otimes\Q_\ell$.}

\nfproof{Proof.}{Fix $i$ and take one isolated multiplicative place away from $\ell$. A pole of $j$ gives a Tate curve after finite extension. Indeed invert the series for $1/j$ [Ta1, (18)] and then split the twist. The coordinates are already split. By Tate uniformization [Ta1, Theorem 1], inertia acts through a nontrivial unipotent subgroup. Indeed the $\ell$-power roots of the period have unbounded ramification because its valuation is positive. In a degree-$b$ construction the rational irreducible pieces are}
\dispeq{\operatorname{Sym}^{b-2a}(V_i\otimes\Q_\ell)\otimes\det(V_i\otimes\Q_\ell)^a.}{}

On $V_i$ the inertia-fixed line has weight zero and determinant weight two. Thus the kernel of the inertia logarithm in the displayed summand has weight $2a$. The other labels have good reduction, giving weight $4-b$. After twist two the weight is $2a-b$. A fixed vector must have weight zero, hence $b=2a$.\par

This argument survives finite extension. Intersecting the conditions from the separate places leaves only determinant copies. Their total twist cancels and they are indeed fixed. No integral decomposition of tensor powers into irreducibles is required.\qed\par

\subsection*{3.3  Primitive generators}

Use $\Gamma^2 L=(L\otimes L)^{\rm swap}$, the lattice of symmetric tensors. This is the integral determinant lattice in degree two, with twist understood. In a split basis the square $u^2$ corresponds to $A_u=u^*[0]$. The symmetric cross tensor gives\par
\dispeq{B_{uv}=A_{u+v}-A_u-A_v.}{}

For a basis $x,y$ in elliptic degree one with $x\wedge y$ the point class after twisting, the mixed tensor is $x_u\wedge y_v-y_u\wedge x_v$. It is primitive even at two. A normalized diagonal, using $u-v$ in place of $u+v$, has the opposite sign.\par

Let $W(L)$ be the intersection of the rational determinant space in degree four with the integral lattice in $\bigwedge^4(V\otimes L)$, with the two determinant factors accounting for the twist. On slots of degrees $(2,2)$ use two origins. On $(2,1,1)$ use an origin and a cross. On four distinct slots the three products of crosses are indexed by the matchings\par
\dispeq{12\mid34,\qquad 13\mid24,\qquad 14\mid23.}{}

They sum to zero. In fact a word containing two $x$'s and two $y$'s has zero coefficient for the pairing of like letters and opposite unit coefficients for the other two. In this order, the rows for $xxyy$ and $xyxy$ are $(0,-1,1)$ and $(1,0,-1)$. Thus a minor is a unit. The rational dimension is two by the decomposition of $V^{\otimes2}$ into determinant and symmetric square over $\Q_\ell$. The matchings permute without signs since cross divisors are symmetric and have even degree. This is the four-slot instance of classical matching straightening [HMSV, \S{}2]. Compare the broader geometric calculation announced in [Liu].\par

For $a=\operatorname{rk} L$ we find\par
\dispeq{\operatorname{rk} W(L)=\binom a2+3\binom a3+2\binom a4=\frac{a^2(a^2-1)}{12}.}{}

Lemma 2 permits four degrees on one label or two on each of two labels. The unit minors and integral \spelling{Künneth} decomposition give\par
\dispeq{\mathcal N=\bigoplus_i W(L_i)\ \oplus\ \bigoplus_{i<j}\Gamma^2 L_i\otimes\Gamma^2 L_j.}{(1)}

In each slot component a full-rank unit minor makes the span a direct summand. Taking complements on both sides shows that the tensor products in (1) stay saturated. Each generator is a product of divisors over $K$. Conversely every geometric cycle is defined over a number field and so satisfies the rational bound after finite extension. Intersecting with integral cohomology gives (1) over $\Z$ and over each $\Z_\ell$.\par

\subsection*{3.4  Numerical equivalence}

The rational pairing on the special-linear invariant spaces in complementary degrees is perfect by semisimplicity and the perfect full pairing. The complementary invariants are algebraic. In each \spelling{Künneth} component interchange the empty and full elliptic slots and retain the degree-one matchings. This gives the required generators even in dimensions two and three. Thus vanishing of all geometric intersection numbers implies homological triviality. The converse follows from compatibility with intersection.\par

Thus $N^2(\bar A)=\mathcal N$. This uses rational nondegeneracy only. The target over $F$ is $\mathcal N^H\otimes\Z_\ell$ by Lemma 2 over $FK$, since taking the common kernel of $g-1$ for $g\in H$ commutes with flat extension of scalars. Comparing the image of the same integral cycles gives\par
\dispeq{M_\ell(A_F/F)\simeq D(A_F/F)\otimes\Z_\ell.}{}

If a geometric class has a cycle over its stabilizer field, transfer realizes its orbit sum once. Throughout, the stabilizer field for $S\subset H$ means $(FK)^S$. Invariance of a \emph{class} alone gives no such cycle. We will give equations for stable subschemes, or use line bundles already defined over the indicated fields.\par

\section*{4. Descent up to a character group}

\subsection*{4.1  One label}

\nftheorem{Lemma 3.}{Every invariant in the pure part $W(L_i)$ of (1) is represented over $F$. For a mixed pair the same holds on every summand of $\Gamma^2 L_i\otimes\Gamma^2 L_j$ except possibly $R_i\otimes R_j$.}

\nfproof{Proof.}{Pass to $L=\Z\star\oplus I$. The effective cyclic subgroup acts freely on the $n$ positions, possibly with several orbits. Write $A_{e_u-e_v}$ for the origin pulled back by the map corresponding to $(s-1)^{-1}(e_u-e_v)$ in $R$. The edge squares for unordered pairs form a permutation basis of $\Gamma^2 I$. Indeed a symmetric integer matrix with row sums zero is specified freely by its off-diagonal entries. Each edge square has just one off-diagonal pair with entries $-1$. Edge reversal preserves its kernel as a scheme, so the divisor descends.}

Embed $W(I)$ in $W(P)$ using the primitive inclusion of map lattices. Project to the components on four distinct positions. Each matching on a four-set lifts by\par
\dispeq{A_{e_i-e_j}A_{e_k-e_l}.}{}

Indeed the two cross terms give precisely that symbol. In the kernel there is one class per unordered triple, given by\par
\dispeq{A_{e_i-e_j}A_{e_i-e_k}.}{}

Both edge pairs extend to a spanning tree and so to a basis of $I$. Their equations give a smooth joint kernel cut out with multiplicity one. Changing the root of a triple composes the two maps with an integral unimodular matrix. The inverse image of the two origins is unchanged as a scheme.\par

The coefficient of the triple class in pattern $(2_i,1_j,1_k)$ is a unit. It is zero on the corresponding patterns for all other triples. Thus the family is primitive. The identity\par
\dispeq{\operatorname{rk}W(I)=\binom n3+2\binom n4}{}
shows that it exhausts the kernel.\par

For each four-set, its stabilizer permutes the three matchings. There is no sign, by \S{}3.3. The kernel of this permutation presentation is a trivial integral line. Its first cohomology vanishes since the stabilizer is finite. Thus one lifts a fixed class to a fixed combination of matchings \emph{before} transfer. On a matching stabilizer the equations may change sign or switch places, preserving the joint kernel. Descent of the subscheme and transfer realize the required matching sums. What remains is an invariant combination of the independent triple classes. Their joint kernels also descend to their stabilizers, giving each orbit sum once.\par

With two star degrees we have the origin times $\Gamma^2 I$. For star degree one project to the distinct slots $\star,i,j,k$ in $\Z\star\oplus P$. A matching pairing the star with $i$ lifts up to sign by\par
\dispeq{B_{\star,e_i-e_j} A_{e_j-e_k}.}{}

The only surviving term is minus the matching of the star with $i$ and $j$ with $k$. Surjectivity follows since the three lifted matchings span. Both ranks are $2\binom n3$, by subtracting the star degrees zero and two from $\operatorname{rk}W(L)$. Thus the projection is an integral isomorphism. The effective triple stabilizer is trivial or has order three. In the latter case the matchings cycle and their quotient by the sum has no rational invariants, hence no integral ones. Otherwise transfer any lift from the effective splitting field. This settles the pure part.\par

Finally, on each label the degree-two decomposition is\par
\dispeq{\Gamma^2 L_i=\Z\oplus R_i\oplus\Gamma^2 I_i.}{}

If one factor has a permutation basis, the partner on each orbit must be fixed by the stabilizer of its representative. For a permutation partner use its orbit sums. In $R_j$ a fixed vector is a morphism over that field, so its normalized diagonal with the star is defined there. Multiply the divisors and transfer. Only the two $R$ terms together remain.\qed\par

\subsection*{4.2  Mixed labels}

The exceptional tensor uses degree one in each of $E_i,E_i^0,E_j,E_j^0$. It fits in an exact sequence of $H$-lattices\par
\dispeq{0\to\Z\to P_i\oplus P_j\to P_i\otimes P_j\to R_i\otimes R_j\to0.}{}

The maps on the left send $1$ to $(N_i,-N_j)$ and $(x,y)$ to $x\otimes N_j+N_i\otimes y$. Exactness follows by splitting off the primitive norm vectors over $\Z$. Let $T$ denote the image in $P_i\otimes P_j$.\par

\nftheorem{Lemma 4.}{The two connecting maps give a natural isomorphism}
\dispeq{\frac{(R_i\otimes R_j)^H}{\operatorname{im}((P_i\otimes P_j)^H)}\ \simeq\ (H/(U_iU_j))^\ast .}{(2)}

\nfcontinue{The denominator is represented over $F$. If $d_{ij}>1$, the triangle (3) generates the quotient.}

\nfproof{Proof.}{Both permutation terms have vanishing first cohomology. Thus the left side is $H^1(H,T)$, which identifies with}
\dispeq{\ker\big(H^2(H,\Z)\to H^2(H,P_i\oplus P_j)\big).}{}

Indeed the $H^1$ of a permutation summand is a homomorphism group from a finite stabilizer to $\Z$, hence zero. Use $0\to\Z\to\Q\to\Q/\Z\to0$ and Shapiro's lemma in degree two. In character groups the maps are restrictions to $U_i$ and minus restrictions to $U_j$, repeated once per orbit. This proves (2). Pairs of coordinate maps are defined over their joint stabilizer field. Transfer their products of normalized diagonals to realize the denominator.\par

Note the direction of the comparison. The quotient computed in (2) uses only the classes obtained from the integral permutation tensor. On passing to all cycles it maps onto the part still unaccounted for by Lemma 3. Injectivity for that larger cycle image will require an independent lower bound.\par

Here is the character map on representatives. Number the common quotient by a generator. On each side the positions break into orbits of length $h_i$ or $h_j$. Choose a base position in each orbit. The image of $g$ in $C_d=\Z/d$ labels the translate by $g\in H$ of a base position, independently of the choice of translating element. Sum \emph{all} maps over a given label $u$ across every orbit. These block sums span a primitive copy of $R(d)=\Z[C_d]/\Z N_d$ on each side. Indeed the blocks are disjoint and nonempty and the sum of their indicators is the full norm. This also proves that the only relation is sum zero.\par

For a map $r$ to $E$ use the pullback by $(1,r)$ of the normalized divisor class\par
\dispeq{[\Delta_E]-[E\times0]-[0\times E].}{}

We take pullbacks on line bundles. Write $D_u,J_v$ for these normalized classes between the respective stars and the coordinate sums. Both lists sum to zero in cohomology by additivity of the mixed part. Put\par
\dispeq{\tau_{ij}=\cl\bigg(\sum_{0\le u<v<d} D_u\boxtimes J_v\bigg).}{(3)}

Before quotienting, the regular tensor lift is the sum of $e_u\otimes e_v$ for $u<v$. A simultaneous shift changes it by\par
\dispeq{N_d\otimes e_0-e_0\otimes N_d.}{}
The difference vanishes in $R(d)\otimes R(d)$. Lift it to $(-e_0,e_0)$ in the middle permutation sum and take the cyclic norm. The result $(-N_d,N_d)$ represents $-1$ in $H^2(C_d,\Z)=\Z/d$. This is the second boundary in the cyclic resolution. Inflate to $H$ and use the block indicators just constructed. Each norm vector maps to the full norm on its side, so the map on the leftmost $\Z$ is the identity. The resulting character of $H$ has order $d$, with no factor from orbit lengths or their number. The two normalized diagonal signs cancel.\qed\par

All sums above a quotient position are defined over $F_i\cap F_j$, so transfer realizes $d\tau_{ij}$. Lemmas 3 and 4 have given a surjection from the direct sum of the character groups to $D(A_F/F)$. Other cycles might still impose relations. To exclude them, we test the classes at the places chosen in \S{}3.1.\par

To test the triangle, identify the parallel orbits equivariantly. Adding their tuples coordinatewise sends the full trace kernel to the sum kernel on one orbit. Inserting a tuple in the chosen orbit and zeros elsewhere gives an $F$-defined section. It restricts the block sums in (3) to that orbit. We need no section from the $d$-position kernel into the $h_i$-position kernel.\par

For $d=2$ the triangle has the single term $D_0\boxtimes J_1$. For $d=3$ it is\par
\dispeq{D_0\boxtimes(J_1+J_2)+D_1\boxtimes J_2.}{}
 It is the change of a lift under a cyclic shift that detects the order in (2). An invariant geometric cycle class could still be represented by a different cycle over the base. The next step rules this out.\par

\section*{5. A component pairing}

The test needs two kinds of independence. Changing an extension to a regular model adds vertical components. Changing an arithmetic lift of a geometric class gives a Galois cohomology ambiguity. We remove them separately. For component matrices see [Ra, \S{}8] and [BL, \S{}\S{}1--2], and for related specialization arguments [EW, \S{}\S{}2, 4] and [CT, \S{}2].\par

Let $k/\Q_p$ be finite, with valuation ring $O_k$. Write $O=O_k^{\rm sh}$, $L=\operatorname{Frac}(O)$ and $\kappa$ for the geometric residue field. Thus $L$ is the union of the finite unramified extensions inside a chosen algebraic closure. Set $m=\ell^a$, $a\ge1$, $\ell\ne p$ and $\Lambda=\Z/m$. Take the following data over $k$ and $O_k$.\par

\nfitem{A smooth proper geometrically connected $X/k$ with smooth proper model $\mathcal X$ of relative dimension $t\ge1$ and torsion-free geometric $\Z_\ell$-cohomology in all degrees.}
\nfitem{A smooth proper geometrically connected curve $D/k$ with a proper regular model $\mathcal D$ whose special fibre is reduced with normal crossings and smooth geometric components $\Gamma_b$.}
\nfitem{A smooth proper geometrically connected $Y/k$ and two points $y,y_0\in Y(k)$.}

Let $w_b$ be integers constant under Frobenius such that the row of weights annihilates the intersection matrix modulo $m$. On the image of $H^2(\mathcal D_O,\mu_m)$ in $H^2(D_L,\mu_m)$ define\par
\dispeq{\mathcal L(u)=\sum_b w_b\,\deg_{\Gamma_b}(\widetilde u)\pmod m.}{(4)}

The degree of an extension $\widetilde u$ means restriction followed by trace to $\Lambda$. To check independence, localization puts the difference of two extensions in the image of degree-two cohomology with supports on the special fibre. Removing its crossings induces an isomorphism on that support group. Indeed the crossings have codimension two in the regular model and the support groups in degrees two and three there vanish by purity. The remaining opens of the components are disjoint and connected. Divisor purity gives one generator per component, represented on the model by its divisor class. Their degree vectors are the columns of the intersection matrix. Thus (4) is well defined on the stated image.\par

Choose a $\Z_\ell$-linear form $\phi$ on $H^2(\mathcal X_\kappa,\Z_\ell(1))$ vanishing on its \emph{integral} Frobenius invariants. Torsion-freeness, \spelling{Poincaré} duality and smooth proper base change identify its reduction with pairing against\par
\dispeq{\lambda\in H^{2t-2}(\mathcal X_O,\Lambda(t-1)).}{}
Indeed restriction to the closed fibre over the strictly henselian base is an isomorphism here. The class $\lambda$ need not be Frobenius-fixed.\par

On $(X\times D\times Y)_L$ let $P$ project to $(D\times Y)_L$ and $Q$ to $X_L$. Write $s_y,s_{y_0}:D_L\to(D\times Y)_L$ for the two sections and $\lambda_L$ for the generic restriction. For\par
\dispeq{\alpha\in H^4((X\times D\times Y)_L,\Lambda(2))}{}
define the contraction by\par
\dispeq{u(\alpha)=(s_y^*-s_{y_0}^*)P_*(\alpha\cup Q^*\lambda_L)\in H^2(D_L,\mu_m).}{}
Here $P_*$ is smooth proper trace of degree $-2t$ and twist $-t$.\par
\nftheorem{Lemma 5.}{The value $u(\alpha)$ depends only on the restriction of $\alpha$ to the geometric generic fibre. When $\alpha$ is the class of a cycle over $k$ pulled back to $L$, the value $u(\alpha)$ extends to $\mathcal D_O$ and $\mathcal L(u(\alpha))=0$.}

\nfproof{Proof.}{First let two arithmetic lifts have the same geometric restriction. After cup product and trace their difference restricts to zero geometrically, by base change for smooth proper trace. The field $L$ has $\ell$-cohomological dimension one. Indeed wild inertia is pro-$p$, and tame inertia has pro-$\ell$ factor $\Z_\ell(1)$ [St], by passage to the tame limit. Hochschild--Serre therefore identifies the kernel of geometric restriction in degree two on $(D\times Y)_L$ functorially with}
\dispeq{H^1\big(L,H^1((D\times Y)_{\bar L},\mu_m)\big).}{}

The two pullbacks on geometric degree one agree. By the degree-one product formula they are the identity on the summand from $D$ and zero on that from $Y$. Their difference kills the displayed kernel. This proves independence in $H^2(D_L,\mu_m)$ without asserting extension for an arbitrary lift.\par

{\bol Take the sections first.} Let $Z$ be a codimension-two cycle over $k$ on $X\times D\times Y$. Let $j_y$ insert $y$ as the last coordinate on $X\times D$, and define $j_{y_0}$ similarly. Put $Z^{\prime}=j_y^!Z-j_{y_0}^!Z$ in $\CH^2(X\times D)$. For the projections $p_L,q_L$ to $D_L,X_L$ we need the arithmetic identity\par
\dispeq{u(\cl_m(Z_L))=p_{L*}\big(\cl_m(Z^{\prime}_L)\cup q_L^*\lambda_L\big).}{}

Both squares for the sections and $P$ are cartesian. The derived trace commutes with these base changes [SG, XVIII, 2.9, Var 2 and (2.13.1)--(2.13.2)], and the cup factor from $X$ pulls back unchanged. It remains to justify compatibility with the refined pullbacks even when a section meets the support improperly. This assertion is needed over the ground field. An identity after geometric restriction alone would lose the information in $H^2(D_L,\mu_m)$ used in (4).\par

{\bol Pullback along a fibre.} In a neighbourhood of each rational point of $Y$ choose \spelling{étale} coordinates vanishing there. Shrink so that their common zero is that point alone. The section factors through the successive coordinate cuts, each a smooth principal divisor on the preceding smooth scheme. Take their products with $X\times D$. Refined pullback for the section is the composite of the divisor pullbacks [St, Tags 0FEZ and 02T7].\par

At one cut $i:H\to V$, an integral term meeting $H$ properly gives the usual Cartier intersection with multiplicities. Its arithmetic class is $i^*$ of the class of the term [Sch, Lemma A.21(1) and its finite-coefficient proof]. Disjoint terms give zero. For a term contained in $H$, the refined class on $H$ is zero because the normal line is trivial. In cohomology the term has class $i_*\beta$ for its class $\beta$ on $H$, by proper pushforward [Sch, Lemma A.21(2)]. Under purity the map\par
\dispeq{Ri^!\Lambda\simeq\Lambda(-1)[-2]\longrightarrow i^*\Lambda=\Lambda}{}
is a class in $H^2(H,\Lambda(1))$. It is the pullback of the divisor class, as seen by applying the map with twist one and shift two to the purity generator. This is $c_1(\mathcal O_V(H)|_H)=0$. Thus $i^*i_*\beta=0$ as well. Iteration gives the identity for every $Z$.\par

{\bol Extension with support.} Choose a representative of $Z^{\prime}$ over $k$. For each integral term form its reduced horizontal closure $W$ in\par
\dispeq{V=\mathcal X\times_{O_k}\mathcal D.}{}
The ambient scheme is regular even at crossings, being smooth over the regular model $\mathcal D$. Each $W$ has codimension two by the dimension formula. On its regular locus use the purity class in degree four with twist two.\par

Excellence makes the regular locus open in $W$. Its complement $T$ has codimension at least three in $V$. Stratify $T$ by regular locally closed pieces. Localization and absolute purity for each regular pair [G, \spelling{Exposé} XVI, Theorem 3.1.1], [Fu] give $H_T^j(V,\Lambda(2))=0$ for $j<6$. In particular degrees four and five vanish. Thus restriction is an isomorphism\par
\dispeq{H_W^4(V,\Lambda(2))\longrightarrow H_{W-T}^4(V-T,\Lambda(2)).}{}
On the regular locus the purity class is locally the product of the Kummer classes of two successive parameter divisors [G, XVI, 2.3.2]. This checks reduction of coefficients there, since purity identifies the group with $H^0(W-T,\Lambda)$. Uniqueness preserves this compatibility on extending. The same argument gives the ordinary supported class over $k$.\par

Forget supports, sum with the original coefficients and base change to $O$. Denote the resulting degree-four class at level $\ell^a$ by $z_a$, with twist two. Let $p,q$ project this product to $\mathcal D_O,\mathcal X_O$ respectively. Then\par
\dispeq{\widetilde u=p_*(z_a\cup q^*\lambda)\in H^2(\mathcal D_O,\mu_m)}{}
extends $u$. Write $i_b:\Gamma_b\to\mathcal D_O$ for the component map. On $\mathcal X_\kappa\times\Gamma_b$ use $p_b,q_b$ for the projections to $\Gamma_b,\mathcal X_\kappa$, and $z_{a,b}$ for the restriction of $z_a$. Define\par
\dispeq{v_a=\sum_b w_b\,q_{b*}z_{a,b}\in H^2(\mathcal X_\kappa,\Lambda(1)).}{}
Here $p$ is smooth proper over the whole model and $q_b$ integrates over a smooth curve. Trace for $p$ commutes with pullback along $i_b$, with no flatness required of $i_b$ [SG, XVIII, 2.9, Var 2]. Trace in stages [SG, XVIII, 2.9, Var 3 and (2.13.1)--(2.13.2)] and the projection formula over $\kappa$ give\par
\dispeq{\sum_b w_b\operatorname{tr}_{\Gamma_b}(i_b^*\widetilde u)
=\sum_b w_b\operatorname{tr}_{\mathcal X_\kappa\times\Gamma_b}
(z_{a,b}\cup q_b^*\lambda_\kappa)}{}
\dispeq{=\operatorname{tr}_{\mathcal X_\kappa}(v_a\cup\lambda_\kappa).}{}
No trace for the whole singular special fibre is used. Construct $z_a,v_a$ from the same cycle at all levels. Restrictions and traces commute with reduction and $v_a$ is Frobenius-fixed. Indeed the closures were taken over $O_k$, and the weights are constant on component orbits. Thus they are reductions of a single integral fixed class $v$. The last trace equals $\phi(v)\bmod m=0$.\qed\par

Reduction modulo $m$ gives the same conclusion for a class in $\CH^2(X\times D\times Y)\otimes\Z_\ell$. Thus one lift over $L$ for which $u$ extends and (4) is nonzero rules out agreement in geometric cohomology modulo $m$ with the class of any cycle over $k$ with these coefficients. The tested class can itself be algebraic over a finite extension. A modular invariant need not lift to an integral invariant. Killing all modular invariants could discard the test.\par

In our applications the lift over $L$ is a sum of products with a divisor on $X$. On a term $B\boxtimes J$ with $J$ on $D\times Y$ the projection formula gives\par
\dispeq{u=\phi(\cl(B))\,(s_y^*\cl(J)-s_{y_0}^*\cl(J))\pmod m.}{}
Here the good geometric class is read on the special fibre by smooth proper base change.\par

\section*{6. Exact order and global consequences}

Use the place $v$ marked in \S{}3.1 for a listed $F$ and the pair $i<j$, with $d=d_{ij}>1$. We have $F_v=\Q_p$. Number the common quotient in (3) by the arithmetic Frobenius at this place. Fix an embedding into a local algebraic closure.\par

\nftheorem{Proposition 6.}{For every finite extension $k/\Q_p$ of ramification index $e$ and residue degree $f$, the image of $\tau_{ij}$ in $M_\ell(A_k/k)$ has order $\ell^{v_\ell(h)}$, where}
\dispeq{a=\gcd(d,f),\qquad h=d/a.}{}

\nfcontinue{Local realization by cycles over $k$ with $\Z_\ell$ coefficients for every prime $\ell\mid d$ is equivalent to $d\mid f$.}

\nfproof{Proof.}{Over $\Q_p$ the common field in (3) completes to the unramified degree-$d$ extension. Over $k$ its compositum has degree $h$, the order of the $f$th power of Frobenius. Transfer over that compositum gives $h\tau_{ij}$ on the original product. This suffices if $h=1$ or $\ell\nmid h$, in particular for $\ell=p$.}

Suppose $\ell\mid h$. Insert the two selected orbits by the sections of \S{}4 and set every other label to its origin. The good variety $X$ is $E_i$ times its trace kernel for the unramified degree-$h_i$ extension of $\Q_p$, base changed to $k$. It has good reduction by unramified descent. Take $D=E_j$ and $Y$ its degree-$h_j$ trace kernel with the same base change. Write\par
\dispeq{N=e n_j,\qquad r=h_j/\gcd(h_j,f),\qquad m=\ell^{v_\ell(N)}.}{}

Since $d\mid h_j\mid n_j$, we have $h\mid r\mid N$ and $p\nmid r$. Here $N\ge2$. The split multiplicative model has $v_k(j(D))=-N$. Inverting $1/j=q+\cdots$ in [Ta1, (18)] gives a period $q\in k$ of valuation $N$. Equal $j\ne0,1728$ allows only a quadratic twist. For $p>3$, a split node on a minimal short model reduces to $y^2=(x-r_0)^2(x+2r_0)$ with $3r_0$ a nonzero square. Thus $-c_6$ reduces to $(12r_0)^3$ and is a square unit by Hensel. The Tate model has the same square class since it reduces to $y^2+xy=x^3$. Twisting by $d_0$ multiplies $-c_6$ by $d_0^3$ up to a sixth power, forcing $d_0$ square. Thus the uniformization is over $k$.\par

For the split $N$-gon [Ta2] one can also see the resolution directly. Write $y^2=F(x)$ in short form and lift $r_0$ to the root $R$ of $F^{\prime}$ reducing to it. The other critical value is a unit, so the resultant formula for the discriminant gives $v_k(F(R))=N$. In the completed local ring take a square root of the unit $x+2R$ in\par
\dispeq{F(x)=F(R)+(x-R)^2(x+2R).}{}
Factoring the difference of squares gives $UV=\pi^N$ up to a unit for a uniformizer $\pi$. Blowing up the closed point gives regular outer charts and the middle equation $uv=\pi^{N-2}$. At $N=2$ the exceptional conic is split. At $N>2$ the two exceptional lines meet at the new centre, regular for $N=3$. Induction inserts a chain of $N-1$ split components between the two branches of the original nodal cubic.\par

Label the split components cyclically from the identity by $0,\ldots,N-1$ and use the labels as weights. Each intersection column gives a second difference, zero modulo $N$. When $N=2$ both nodes count, giving diagonal entries $-2$ and off-diagonal entries $2$.\par

The class $[P]-[0]$ for $P\in D(L)$ extends by closure. Its value under (4) is additive in $P$ via $\Pic^0$, and onto by lifting a smooth point of component one. Tate uniformization gives $D(L)=L^\times/q^\Z$ by passage to the unramified union. Since $O^\times$ is $m$-divisible by Hensel, (4) on these classes is valuation up to a unit modulo $m$. Scale the weights by the inverse unit.\par

{\bol The bad factor.} In the unramified extension of $k$ of degree $r$ choose $z$ of norm $q$ and valuation $N/r$. A uniformizer power gives the valuation. The residue norm is onto and a remaining principal unit has an $r$th root in $k$ by Hensel.\par
On the bad orbit through zero put the Tate point of $z$ and its conjugates in Frobenius order. Put zero elsewhere. This is equivariant for the action over $k$, which advances by the $f$th power of the original shift. The sum is represented by $q$, so the tuple gives $y\in Y(k)$. Use $y_0=0$. The active quotient positions are\par
\dispeq{0,a,2a,\ldots,(h-1)a.}{}

Each receives $r/h$ points. Restriction of the normalized diagonal at a point, minus restriction at the origin, gives the point difference on the other slot. Thus $J_v$ contributes $(r/h)(N/r)=N/h$ at every active index and zero elsewhere.\par

{\bol The good factor.} The mixed summand of $H^2(\mathcal X_\kappa,\Z_\ell(1))$ is\par
\dispeq{\big(H^1(E_i)\otimes H^1(E_i)\big)(1)\otimes R(h_i),}{}

where the elliptic cohomology is on the geometric special fibre. On the first tensor the eigenvalues are $1,1$ and the $f$th powers of the two ratios of the ordinary Frobenius roots. These ratios have nonzero $p$-adic valuation and cannot cancel coordinate characters. The rational coordinate invariants have representatives constant on each orbit, by averaging.\par

Choose positions over $0,a$ in one residue orbit. The orbit of zero maps onto all active positions. The difference of their coefficient functionals kills the norm relation and every rational fixed coordinate vector. Tensor with an integral form taking value one on the primitive normalized diagonal in the elliptic tensor. Extend by zero on unmixed parts. This kills the integral fixed lattice and takes values $1,-1$ on $D_0,D_a$, zero on the other $D_u$.\par

{\bol Evaluation.} The graph sum over $L$ gives an arithmetic lift. Cup product and projection on the good factor evaluate its $D_u$ by the chosen form. The point differences on $D$ extend. The active entries above rows $0,a$ in (3) number $h-1,h-2$ respectively, so (4) gives\par
\dispeq{\frac{N}{h}\pmod{\ell^{v_\ell(N)}},}{}

of order $\ell^{v_\ell(h)}$. If a cycle with $\Z_\ell$ coefficients over $k$ had geometric class $b\tau_{ij}$, pull it back to the selected product. Lemma 5 compares its arithmetic class with $b$ times the graph lift and forces $\ell^{v_\ell(h)}\mid b$ in $\Z_\ell$.\qed\par

A difference between arbitrary good positions could detect a fixed vector. On the bad side one point per active quotient position need not be a rational tuple. The two choices in the proof take place within whole residue orbits.\par

The modulus can be larger than the order being proved. With $d=n_j=12$, $e=6$ and $f=8$ one has $N=72$, $h=3$. The value $24$ has order three modulo nine and disappears modulo three. Likewise for $d=n_j=2$ a totally ramified quadratic extension gives two modulo four, whereas an unramified quadratic extension removes the obstruction.\par

\subsection*{6.1  Exhaustion and field maps}

\nfproof{Proof of the cokernel assertions of Theorem A.}{Let an integral sum $\sum_{i<j} b_{ij}\tau_{ij}$ be numerically represented over $F$. By \S{}3.4 this is a cohomological equality for every $\ell$. Pull it back to the indicated pair, putting all other labels at zero. The pullback on smooth Chow groups exists without proper-intersection assumptions. It fixes this term and kills every other triangle in cohomology, since each uses both its labels in positive degree. At its own mark Proposition 6 with $e=f=1$ gives}
\dispeq{\ell^{v_\ell(d_{ij})}\mid b_{ij}\qquad(\ell\mid d_{ij}).}{}
Hence $d_{ij}\mid b_{ij}$ for each pair separately. No relation between distinct pairs remains. The character surjection of \S{}4.2 is injective, because the entire cycle image has been tested. Comparison in \S{}3.4 proves the assertion for the full integral Tate cokernel.\qed\par

The two boundaries in (2) commute with restriction and corestriction. In a tower $F\subset F^{\prime}$ with new image $H^{\prime}\subset H$ regard each character as a character on $H$. Restriction gives the character on $H^{\prime}$, trivial on the new two kernels. On geometric classes, cycle transfer sums over $H/H^{\prime}$ with multiplicity\par
\dispeq{[F^{\prime}:F]/[H:H^{\prime}].}{}
Indeed the embeddings over $F$ mapping to each coset form equal fibres. In towers inside $K$ the multiplicity is one. For a single repeated cyclic field in such a tower and compatible generators, restriction reduces residues and transfer multiplies by the index. This follows by evaluating corestriction at a generator via the group transfer to its index power. The identifications with the full character groups require the equalities at both levels.\par

{\bol Minimal extension for one character.} For a marked pair, any finite extension $F^{\prime}/F$ realizing the generator at all primes dividing $d$ must have $d\mid f_w$ at every $w$ above the mark $v$, by Proposition 6. Thus $d$ divides $[F^{\prime}:F]=\sum_{w\mid v} e_w f_w$. The common field attains the minimum $d$. At that degree there must be a single place above $v$, unramified of degree $d$. We have no global sufficiency assertion for this local test alone.\par

For a multiple $b\tau_{ij}$ the least degree is likewise its order\par
\dispeq{q=d/\gcd(b,d).}{}

More precisely, one may ask for a numerical representative or realization at all coefficient primes. The character vanishes on the index-$q$ subgroup of the common quotient. By naturality of (2) and realization of its denominator, the class becomes a cycle class over the degree-$q$ intermediate field, even if unlisted. Conversely the local order for $b\tau_{ij}$ is the $\ell$-part of $q/\gcd(q,f_w)$ by Proposition 6. Thus $q\mid f_w$ at every $w$, forcing $q\mid[F^{\prime}:F]$.\par

For a sum of classes one can also describe the splitting fields inside $FK$ if the list includes all intermediate fields between $F$ and $FK$. View the component characters as characters of $H$. By Theorem A and restriction, the sum is realized over an intermediate field precisely when its subgroup is contained in the intersection of their kernels. The smallest such field is fixed by that intersection. Its degree can exceed the order of the sum.\par

For instance, take two independent quadratic fields, each twice over $\Q$. The class with both coordinates nonzero has order two. Each component is killed inside its own quadratic field. To kill their sum inside the compositum requires both characters to vanish, hence degree four. This last conclusion is confined to intermediate fields.\par

\subsection*{6.2  Fields beyond the prescribed list}

Suppose the original list included \emph{every subfield of $K$}. This finite enlargement is made before choosing the curves.\par

\nftheorem{Extension criterion.}{Let $F$ be any number field and $F_0=F\cap K$. Then $D(A_F/F)$ is a direct sum of cyclic quotients, one of order $m_{ij}\mid d_{ij}$ per pair. For $d=d_{ij}>1$, let $v$ be its marked place over $F_0$, and let $f_w$ be the residue degree of $F_w/(F_0)_v$ for $w\mid v$. Then}
\dispeq{d/\gcd(d,(f_w)_{w\mid v})\ \mid\ m_{ij}\ \mid\ d.}{}

\nfcontinue{Thus the full formula of Theorem A holds if $[F:F_0]$ is prime to every $d_{ij}$.}

\nfproof{Proof.}{The images in $G$ for $F$ and $F_0$ coincide by Galois theory. Thus the same characters and the same triangles give the upper bound. Restriction to a pair followed by pullback along projection acts identically on its triangle and kills every other one. These operations preserve cycles, so the kernel of the character surjection is the sum of its intersections with the individual cyclic factors.}

At each $w$ the local order of the pair class, combining its primary parts in Proposition 6, is $d/\gcd(d,f_w)$. The global order is divisible by their least common multiple, giving the lower bound. Finally the common divisor of the $f_w$ divides $[F:F_0]$ by the local degree formula.\qed\par

\subsection*{6.3  Arithmetic checks at 13}
For $U,V$ use $\Delta=-a(1+432a)$ to check\par
\dispeq{|\Delta_U|=2\cdot 3^3\cdot41\cdot569,\qquad |\Delta_V|=13^2\cdot73009.}{}
The primes 2 and 3 on $U$, and 13 on $V$, have the split tangent cone of \S{}3.1. At $73009$, completing the square gives $x^3+x^2/4+169$ on the right. At its double root $-1/6$ the quadratic coefficient is $-1/4$. The slopes are rational in the residue field since $73009\equiv1\bmod4$. Thus each label has the required isolated multiplicative places.\par

At 13, $5$ is a nonsquare and $864\cdot54\equiv-1$. The counts for $U$ follow by summing $1+\chi_{13}(4x^3+x^2+216)$ over the thirteen abscissas and adding infinity, with $\chi_{13}$ the quadratic character extended by zero. The good Frobenius polynomial is $T^2-6T+13$. The mixed twisted eigenvalues after the quadratic twist are $-1,-1$ and the two negative root ratios. This verifies the functional of \S{}1.2. For $V$ we have $N=r=h=m=2$ in the proof of Proposition 6. Its test reads $1\bmod2$, so it excludes even a geometric congruence modulo two with a local cycle.\par

The degree-four fixed rank is seven as in \S{}1.2. In degrees two and six the weight argument of Lemma 2, with the corresponding total degree and twist, excludes cross-label odd degrees. The mixed pair on a single label changes sign. Thus the only global failure is the indicated order-two class in codimension two. Compare [SS, Theorem 5.3] for divisors and one-cycles on products of Jacobians of pointed curves.\par

\subsection*{6.4  Realizing a finite abelian group}

\nftheorem{Corollary 7.}{Given a finite abelian group $B$ and a finite list of number fields, there is one $A/\Q$ such that over each field $F$ in the list, over $\Q$, and over every number field $F$ with $[F:\Q]$ prime to the exponent of $B$, one has simultaneously for all primes $\ell$}
\dispeq{D(A_F/F)\simeq B,\qquad M_\ell(A_F/F)\simeq B\otimes\Z_\ell.}{}
\nfcontinue{Both isomorphisms describe the entire quotients. For each $F$ the cycles in the second quotient are defined over $F$ and have $\Z_\ell$ coefficients.}

\nfproof{Proof.}{Write $B=\bigoplus_a\Z/n_a$ with $n_a\ge2$. Take distinct prime conductors $q_a\equiv1\bmod 2n_a$ avoiding ramification in the compositum $M$ of the normal closures of the listed fields. For each $a$ use twice the cyclic degree-$n_a$ subfield of $\Q(\zeta_{q_a})$. Inertia at $q_a$ gives the whole corresponding factor and acts trivially on the other fields and on $M$. These inertia images generate the full product over $M$. Thus the selected fields are independent and their compositum $K$ is disjoint from $M$.}

Before choosing the curves include $\Q$ and every subfield of this $K$ in the finite list for Theorem A. Over the originally listed fields and $\Q$, exactly the matched pairs contribute, with orders $n_a$. If $[F:\Q]$ is prime to the exponent of $B$, then $F\cap K=\Q$ since $[K:\Q]=\prod_a n_a$. Apply \S{}6.2 with $F_0=\Q$. This gives dimension $2\sum_a n_a$. For $B=0$ use an elliptic curve, whose codimension-two groups vanish.\qed\par

Using one field $s$ times gives $\binom s2$ copies of its cyclic defect over the bottom field. To realize a positive multiplicity $b$, write $b$ as the sum of at most three nonzero triangular numbers by Gauss's theorem. For each term choose an independent degree-$n$ field and use it $s$ times with $\binom s2$ equal to the term. Then $s\le1+\sqrt{2b}$. The dimension is at most $3n(1+\sqrt{2b})$. This bounds the construction only.\par

The formula also allows a nonzero group strictly between zero groups in a tower. Take two independent cyclic fields of degree $n_a$ for each $a$, with all fields independent. List $\Q$, the fixed field of the product of the diagonal subgroups, and the compositum. Over the bottom field all pairwise intersections are trivial. On each diagonal the two coordinate characters now factor through the same cyclic quotient. Different diagonals are independent. At the top every label splits. Thus $D$ is successively $0,B,0$. New fixed classes appear in the middle.\par

For instance, two independent fields of degrees four and two, each used twice over $\Q$, give $\Z/4\oplus\Z/2$. Four copies of a single quartic field give six quartic factors. These examples have the same exponent. In either case a field containing the whole compositum has zero defect. For fields outside the stated range, \S{}6.2 supplies bounds, without asserting equality in general.\par

\section*{7. Local cokernels on a pair}

Fix the mark of \S{}6 for $i<j$. In this section we consider only the product $A_{ij}=Z_i\times Z_j$. Other labels of $A$ are omitted. Let $k/\Q_p$ be finite of residue degree $f$. Set\par
\dispeq{a=n_i,\quad b=n_j,\quad u=h_i/\gcd(h_i,f),\quad v=h_j/\gcd(h_j,f),}{}
\dispeq{t=\operatorname{lcm}(u,v),\qquad c=\gcd(u,v).}{}

The local coordinate action factors through a cyclic group $S$ of order $t$, generated by simultaneous residue Frobenius. On each list the generator has cycles of length $u$ or $v$, respectively. The two local coordinate splitting fields intersect in the unramified degree-$c$ extension of $k$. The completion of the global intersection generates a possibly smaller field of degree $h=d/\gcd(d,f)$ over $k$.\par

Let $o_\nu$ set one of the four factors $E_i,E_i^0,E_j,E_j^0$ to zero. The commuting maps define the integral projector\par
\dispeq{e_+=\prod_{\nu=1}^4(1-o_\nu^*).}{}

It acts on Chow groups and cohomology. In degree four it selects degree one in each of the four factors. Define the ranks\par
\dispeq{B=ab/t-a/u-b/v+1,}{}
\dispeq{R=\frac{a^2(a-1)(a-2)}{6u}+\operatorname{rk}(\bigwedge^2 L_i\otimes\Gamma^2 L_j)^S.}{}

\nftheorem{Proposition 8.}{For this pair in Theorem A the numerical group $D(A_{ij,k}/k)$ is cyclic of order $c$. For every $\ell\ne p$ one has module isomorphisms}
\dispeq{M_\ell(A_{ij,k}/k)\simeq\Z_\ell^R\oplus\Z_\ell/c\Z_\ell,}{(5)}
\dispeq{e_+M_\ell(A_{ij,k}/k)\simeq\Z_\ell^B\oplus\Z_\ell/c\Z_\ell.}{(6)}

\nfcontinue{The entire $M_p(A_{ij,k}/k)$ vanishes. In particular the orders in Proposition 6 need not exhaust even the local torsion.}

There are two distinct local questions. Proposition 6 follows the restriction of a specified global generator. Proposition 8 also counts the new rational fixed directions and uses the intersection of the local fields themselves. The splittings in (5)--(6) as modules need no choice of rational cycle complement.\par

\subsection*{7.1  The geometrically algebraic part}

\nfproof{Proof.}{Choose compatible algebraic closures $\bar\Q\subset\bar k$. Enlarging the algebraically closed ground field does not change the geometric cycle lattice. Indeed, spread out a subscheme by taking the reduced closure of its image point on the Hilbert scheme over $\bar\Q$ and a connected smooth open containing its generic point. On this open the flat family in the constant smooth proper ambient family gives a section of a constant cohomology sheaf. Its values on the geometric generic fibre and a closed fibre agree. Thus the lattice remains the two-label part $\mathcal N_{ij}$ of (1). The same complementary cycles as in \S{}3.4 identify it with the geometric numerical group.}

Write $T=T^2_\ell(A_{ij,k})^{G_k}$ and $T_{\rm alg}=(\mathcal N_{ij}\otimes\Z_\ell)^S$. The latter is the intersection of $T$ with the geometric cycle lattice, saturated by \S{}3.3. We have\par
\dispeq{0\to D(A_{ij,k}/k)\otimes\Z_\ell\to M_\ell(A_{ij,k}/k)\to T/T_{\rm alg}\to0.}{}
Lemmas 3--4 apply over $k$ with $S$ in place of $H$. Thus the numerical defect is a quotient of $\Z/c$, supported on $e_+$. In particular there is no such defect at $p$.\par

For $\ell\mid c$ form a new triangle over the local common quotient of order $c$. Number the orbits by the local generator, summing over all parallel orbits as in (3). For the lower bound insert one orbit of length $u$ and one of length $v$. This uses the sections of \S{}4 over $k$ itself.\par

Put $N=eb$ with $e$ the ramification index. Use a norm preimage of the period in the unramified extension of degree $v$. All $c$ positions are active with weight $N/c$ each. On the good side subtract coefficient functionals over zero and one of the same orbit. As in Proposition 6 the test is $N/c$ modulo $\ell^{v_\ell(N)}$. Its order is the full $\ell$-part of $c$. Varying $\ell$ proves the numerical assertion. The displayed exact sequence splits as a sequence of modules because $T/T_{\rm alg}$ is free. A class with nonzero image there cannot become algebraic after finite extension. Its geometric class is already outside the geometric lattice.\par

\subsection*{7.2  Ranks away from the residue characteristic}

We compute the rank of this remaining quotient. Work rationally over a coefficient splitting field. On the bad label inertia and weight leave only determinants as in Lemma 2. On the good label the ordinary Frobenius ratio has infinite order, so even after finite extension only words balanced between the two eigenlines survive. The twist cancels the common scalar on balanced words. Consequently only the finite action of $S$ on coordinates remains.\par

In degree two on the good label, one letter from each eigenline gives $L_i\otimes L_i$ rationally, with determinant subspace $\Gamma^2 L_i$. The complementary representation over the coefficient field is the alternating square of $L_i$. The determinant lattice on the bad pair is $\Gamma^2 L_j$. Hence the extra invariants in the mixed part are\par
\dispeq{(\bigwedge^2 L_i\otimes\Gamma^2 L_j)^S.}{}

These two types exhaust the mixed invariants since the bad degree must be even. In degree four on the good label, two letters from each line give $\bigwedge^2 L_i\otimes\bigwedge^2 L_i$. The algebraic subspace is $W(L_i)$. To subtract ranks we may use the permutation model for $L_i$ over $\Q$. At the identity the trace difference is\par
\dispeq{\binom a2^2-\frac{a^2(a^2-1)}{12}=\frac{a^2(a-1)(a-2)}6.}{}

A nonidentity permutation in the effective image has no fixed point. Its trace on $\bigwedge^2 L_i$ is zero except at an involution, when it is $-a/2$. On $W(L_i)$ use the three patterns in \S{}3.3. No triple pattern is fixed since it has a unique doubled position. At an involution there are $a/2$ fixed pairs and $\binom{a/2}2$ stable four-sets. The double transposition fixes every matching and gives trace two modulo the relation. Thus the trace is $a^2/4$. An element of order four has one fixed matching on each stable four-set and hence trace zero. Other nonidentity elements give zero as well.\par

Averaging this difference gives precisely the first term of $R$. For the second term, the trace of $\Gamma^2 L_j$ is $\binom{b+1}2$ at the identity of its effective image, $b/2$ at an involution and zero otherwise. These traces make (5) explicit for any orbit lengths.\par

On $e_+$ the bad tensor square leaves one determinant, while the good one has two balanced words and just one determinant. The extra rank is\par
\dispeq{\operatorname{rk}(R_i\otimes R_j)^S=ab/t-a/u-b/v+1.}{}

Indeed the pairs of positions have orbits of length $t$, and the subtraction removes the two trivial summands by inclusion and exclusion. This proves (6). The extra good direction is already familiar from the ordinary non-CM square [GL, Proposition A.1].\par

\subsection*{7.3  The residue coefficient}

Write $V,W$ for the rational $p$-adic Tate modules of $E_i,E_j$, respectively, and $\chi$ for the cyclotomic character. Thus the cohomology spaces in degree one are $V^\vee,W^\vee$. We may first pass to a finite extension splitting the coordinate action. Over every further finite extension the good ordinary filtration and Tate uniformization give\par
\dispeq{0\to\Q_p(\chi\psi^{-1})\to V\to\Q_p(\psi)\to0,}{}
\dispeq{0\to\Q_p(\chi)\to W\to\Q_p\to0.}{}

Here $\psi$ is the character of the \spelling{étale} quotient of the ordinary $p$-divisible group. Its Tate module is unramified and identifies by reduction with that of the geometric special fibre. A finite image would make points of unbounded $p$-power order rational over one finite residue field. Thus $\psi$ has infinite order. The determinant of $V$ is $\chi$ by the Weil pairing, which gives the stated subline. The character $\chi$ has infinite order on inertia. Thus the two characters are multiplicatively independent.\par

Serre [Se, IV, Appendix A.2.4, Theorem, p. IV-43, (a$^{\prime}$) and (b)] proves that for good ordinary reduction over a field with finite residue field a stable rational complement to the connected line exists precisely when the elliptic curve has CM over an extension. Here we are over finite extensions of $\Q_p$. The first sequence therefore stays nonsplit for the non-CM label, since endomorphisms over the algebraic closure do not change on enlarging algebraically closed fields. Compare [GL, proof of Proposition A.2].\par

The second sequence never splits. Its integral extension class is given at level $p^a$ by the Tate period $q$ modulo $p^a$th powers [Ta1]. After clearing denominators a rational splitting would kill the integral class by some fixed $p^b$. Yet $p^b v_k(q)$ is positive and cannot be divisible by $p^a$ for all $a$. This remains true after any finite extension.\par

For either nonsplit sequence the image is triangular and noncommutative. A commuting image would preserve both eigenspaces of one element with distinct eigenvalues. Hence a nontrivial commutator gives a nonidentity unipotent.\par

To use this observation on both labels together one must control mixed invariants. The two unipotent elements obtained separately need not be independently available on the full tensor product. We use composition factors below.\par

Write $U$ for either nonsplit representation with characters $\alpha$ on the subline and $\beta$ on the quotient. By the Weil pairing we may work with $U$ in place of its dual, adjusting the twist. The even-degree terms other than determinants have the form\par
\dispeq{\operatorname{Sym}^{2j}U\otimes\det(U)^{-j},\qquad j>0.}{}

The fixed subspace of the unipotent is the power of the subline with its twist. Indeed on homogeneous polynomials in a basis it translates the second variable by a nonzero multiple of the first. In characteristic zero invariance forces independence of the second variable. The surviving line has character $(\alpha/\beta)^j$ of infinite order. Thus on either nonsplit label alone only determinants contribute.\par

In a tensor with odd good degree every character factor has a nonzero exponent of $\psi$. No bad factor or Tate twist can cancel it. For the mixed even part use the Weil pairing to identify a pair of degree-one factors with twist one with the endomorphism space of the Tate module. We claim\par
\dispeq{(\operatorname{End} V\otimes\operatorname{End}W)^{G_k}=(\operatorname{End}V)^{G_k}\otimes\Q_p\,\operatorname{Id}_W.}{(7)}

Here and in the preceding argument the field can be any finite extension under consideration. The claim holds even for a split good filtration. Indeed the trace pairing identifies a tensor with a map from $\operatorname{End}V$ to $\operatorname{End}W$. The trace-zero part of $\operatorname{End}W$ has character factors $1,\chi,\chi^{-1}$, whereas those of $\operatorname{End}V$ are\par
\dispeq{1,\quad1,\quad\chi\psi^{-2},\quad\chi^{-1}\psi^2.}{}

Only the trivial character is common. The displayed characters exhaust the composition factors by the triangular filtrations. Any simple submodule of a nonzero image in the trace-zero part would be a common composition factor, hence a fixed line. But a commuting endomorphism of $W$ acts by the same scalar on the subline and quotient, since distinct scalars would split the extension. Subtracting that scalar leaves a map from the quotient to the subline, necessarily zero. This proves (7).\par

For the non-CM pair the scalar assertion holds also on $V$. Thus after splitting coordinates the full rational fixed space is exactly the determinant space. Taking coordinate invariants and using saturation in \S{}7.1 gives $T=T_{\rm alg}$ at $p$. Since $p\nmid c$, this proves $M_p=0$ and completes Proposition 8.\qed\par

For the same degree-$n$ field twice at a mark over $\Q$ put $g=\gcd(n,f)$ and $h=n/g$. Then $u=v=t=c=h$. Put $\epsilon_h=1$ for even $h$ and zero otherwise. The traces of \S{}7.2 give\par
\dispeq{R=\frac{n^2(5n^2-6n+1-3\epsilon_h)}{12h},\qquad B=n^2/h-2g+1.}{}

\subsection*{7.4  Local examples and a CM comparison}

For the quadratic pair at 13 one has $R=B=1$ over $\Q_{13}$. Thus the full local defect at two is $\Z_2\oplus\Z/2$, while the global one is $\Z/2$. After unramified quadratic extension $R=3$ and the torsion vanishes. A ramified quadratic extension leaves $R=1$ and preserves the torsion.\par

Here is an example with larger local torsion. In $\Q(\zeta_5,\sqrt2)$ take generators $\sigma,\eta$ of the factors of orders four and two. Let $K_1,K_2$ be the fixed fields of $\langle\eta\rangle$ and $\langle\sigma^2\eta\rangle$. They are cyclic quartics with quadratic intersection. Use Theorem A over $\Q$ for this pair. At its mark the chosen Frobenius generates both projections. For instance $\sigma$ maps to generators of both quotients. The only unramified quartic inside a fixed local algebraic closure is common to both fields, so $c=4$ although $d=2$. The equal-length trace calculation gives $R=18$, $B=3$. Consequently\par
\dispeq{M_2(A/\Q)\simeq\Z/2,\qquad M_2(A_{\Q_p}/\Q_p)\simeq\Z_2^{18}\oplus\Z/4.}{}

By Proposition 6 the image is the unique subgroup of order two. In general the order detected by the global generator is the $\ell$-part of $h$, whereas local torsion has order the $\ell$-part of $c$. Indeed both local coordinate fields contain the base change of the selected completion of the global intersection, so $h\mid c$. The example shows why the two degrees enter different formulas.\par

Now replace the good curve by $C\colon y^2=x^3-x$ with $p\equiv1\bmod4$, retaining the bad curve and the unramified coordinate action of \S{}7. Use the same notation for the modified pair. For every prime,\par
\dispeq{e_+M_\ell(A_{ij,k}/k)\simeq(\Z_\ell/c\Z_\ell)^2.}{(8)}

The mixed graphs for $1,\iota$, where $\iota(x,y)=(-x,iy)$, span the good balanced directions. Use the ordinary argument away from $p$ and (7) at $p$. They are defined over $k$, since $p\equiv1\bmod4$. Under duality the tensors correspond up to signs to $1,\iota$ on the Tate module. These are saturated at every prime. At odd primes a scalar reduction of $\iota$ would have to be zero by trace and a unit by determinant. At two $\iota$ interchanges the points with abscissas $1,-1$ on $C[2]$.\par

Use (2) for both copies. For $\ell\mid c$, the integral duals to the good tensors annihilate fixed classes after multiplication by the difference of two coordinate functionals in a single Frobenius orbit. A nonbalanced eigenvalue cannot cancel a coordinate character. The test matrix on the triangles is $(N/c)\operatorname{Id}_2$ up to signs. This proves (8). When $a=b=2$ the pure pieces are top classes and the other products descend by axes and invariant graphs, giving the full group. In general (8) concerns a summand.\par

\subsection*{7.5  Further local CM classes}

Continue with the CM replacement in \S{}7.4. Write $X=C\times C^0$, $Y=E_j\times E_j^0$ for the two local labels. Let $e$ be the product of the two positive-degree projectors on $X,Y$ as whole labels. Put $g=a/u$ and let $z=g-1$ if $u$ is even and $v_2(v)\ge v_2(u)$. In every other case put $z=0$.\par

\nftheorem{Proposition 9.}{The full mixed cokernel at every prime is}
\dispeq{eM_\ell(X\times Y/k)\simeq(\Z_\ell/c\Z_\ell)^2\oplus(\Z_\ell/2\Z_\ell)^z.}{(9)}

\nfcontinue{The first part is (8). The remaining part of the full cokernel outside $e$ is the pure defect on $X$, killed by $u$. It vanishes for odd $\ell$, for odd $u$, and for $a=2$.}

For example, use the repeated quartic field in \S{}10 and take residue degree two at its mark. Then $u=v=2$, $g=2$ and $z=1$. At two the four-factor projector gives two copies of $\Z/2$, while the mixed projector gives three. In particular the projected answer (8) can be strictly smaller than the torsion of the local group.\par

\nfproof{Proof.}{The weight argument and (7) exclude odd degrees on either label. In the mixed part, the invariant lattice is thus the $S$-fixed part of}
\dispeq{(\Gamma^2 L_i\oplus\bigwedge^2 L_i)\otimes\Gamma^2 L_j}{}

with coefficients extended to $\Z_\ell$. Indeed the good endomorphisms $1,\iota$ give the symmetric and alternating summands, respectively. For maps $r,s$ denote the mixed class of the second kind by $\gamma(r,s)$. It changes sign on exchange, since the adjoint of $\iota$ is $-\iota$. The primitive two-direction calculation in \S{}7.4 applies to each pair of slots. Over each stabilizer field all invariant divisor classes here descend by [PS, Lemma 1] and the origin.\par

The argument of Lemma 3 handles every product with one permutation factor. Thus only the tensor with $R_j$ needs attention. The symmetric part is handled in Lemma 4 and (8). In the alternating part the summand $\star\wedge R_i$ gives the second copy in (8). What remains is\par
\dispeq{(T\otimes R_j)^S,\qquad T=\bigwedge^2 R_i.}{}

Take a good divisor over each coordinate stabilizer field, multiply and transfer. This realizes the image of $(T\otimes P_j)^S$. The quotient by this image is\par
\dispeq{\ker\big(H^1(S,T)\longrightarrow H^1(\langle\sigma^v\rangle,T)\big),}{}

where $\sigma$ is simultaneous Frobenius. Indeed tensor the norm-vector sequence for $R_j$ with $T$ and use Shapiro on each orbit. Each map is restriction. We still have to test whether other cycles reduce this quotient.\par

On the good side use $P_u=\Z[C_u]$ and its augmentation kernel $I_u$. There is an integral splitting\par
\dispeq{R_i\simeq I_u\oplus P_u^{g-1}.}{}

Use \S{}3.2 to identify $R_i$ with the augmentation kernel on all positions. Align the $g$ parallel lists equivariantly. Retain their sum and the last $g-1$ lists. The sum has augmentation zero. Subtraction recovers the first list, so this is an integral splitting by actual maps, with no averaging.\par

Compute the first cohomology of $T$ over $C_u$. Inflation is an isomorphism since the kernel is finite and $T$ torsion-free. Tensor products with a regular factor have zero first cohomology since the diagonal action becomes induced from the identity subgroup. Also $H^1(C_u,\bigwedge^2 I_u)=0$. Indeed contract by augmentation in\par
\dispeq{0\to\bigwedge^2 I_u\to\bigwedge^2 P_u\to I_u\to0.}{}

Here $I_u^{C_u}=0$. Only the orbit of opposite pairs, for even $u$, contributes to the middle first cohomology. It gives a group of order two, represented in the cyclic norm kernel modulo differences by $e_0\wedge e_{u/2}$. Contraction sends this to $e_{u/2}-e_0$, representing $u/2$ in $H^1(C_u,I_u)=\Z/u$. Indeed $e_1-e_0$ generates the coinvariants of $I_u$, and summing $u/2$ consecutive differences gives this value. This proves the vanishing.\par

Thus only $\bigwedge^2 P_u$ in the $g-1$ individual regular blocks can contribute. For even $u$ put $m=u/2$. In each block, use the orbit of $e_0\wedge e_m$ with stabilizer of the unordered pair $S_0=\langle\sigma^m\rangle$. Its generator acts by sign. Shapiro gives one $\Z/2$. Restriction to $\langle\sigma^v\rangle$ amounts on each resulting orbit to restricting the sign cocycle to the intersection with $S_0$. Indeed evaluation at a chosen pair is the Shapiro map, and all pairs have the same stabilizer since $S$ is abelian.\par

That intersection is generated by the $r$th power of $\sigma^m$, where $r=v/\gcd(v,m)$. A sign cocycle with value one on the generator takes value zero on even powers and one on odd powers. The restriction therefore vanishes exactly for even $r$, equivalently $v_2(v)\ge v_2(u)$. This proves the upper bound in (9).\par

Suppose $r$ is even. In the bad position list choose alternating positions on each $S_0$-orbit of length $r$. Let $J$ be the normalized graph for the sum of the chosen maps. Its cohomology class changes sign under $\sigma^m$ by the full norm relation. In a good regular block write $f_l$ for its cyclically ordered maps. The class\par
\dispeq{\sum_{l=0}^{m-1}\sigma^l\big(\gamma(f_0,f_m)\boxtimes J\big)}{}

is fixed. The product inside is fixed as a class by $S_0$ and defined by divisors over the field of $\langle\sigma^{2m}\rangle$. Its transfer represents twice the sum. It has no good star degree.\par

Pass to the unramified extension of degree $m$, where Frobenius exchanges $f_0,f_m$. In the degree-two balanced lattice on the good special fibre select the coefficient of $\gamma(f_0,f_m)$. This is an integral functional by the primitive calculation of \S{}7.4. Extend it to full cohomology by saturation. A rational fixed vector is balanced, since ordinary unequal root ratios cannot cancel coordinate characters. On the balanced basis the chosen coefficient changes sign under $\sigma^m$, with no contributions from any other basis vector. Thus the form kills integral fixed classes. Among the displayed summands of its block only $l=0$ contributes.\par

On one bad orbit of length $r$ take a norm preimage of the period as in Proposition 6, using zeros elsewhere. Indeed $r\mid v\mid N$ and $p\nmid r$, with $N$ the period valuation, unchanged by this unramified extension. The $r/2$ chosen entries give value $N/2\bmod 2^{v_2(N)}$, of order two. Lemma 5 on $X\times E_j\times E_j^0$ now separates each block. The projector $e_+$ separates (8) from these classes. This proves (9).\par

\subsection*{7.6  The pure CM term}

The pure parts split off by projection and the sections at zero. The bad one descends by Lemma 3. After splitting the good coordinates the entire balanced lattice on $X$ in degree four is generated by products of divisors. For repeated slots use \S{}7.4. On four distinct slots take a Gaussian basis $x,y=\iota^*x$ as in \S{}10.1. Two ordinary matchings and a product of two $\gamma$'s give a unit minor on words of even $y$-count. Indeed use the two rows of \S{}3.3 and the all-$x$ row, which sees only the last product with coefficient $\pm1$. Apply $\iota$ in the first slot to obtain three odd products with a unit minor. The disjoint supports give rank six, the full balanced dimension. Thus transfer kills the pure good defect by $u$. If $a=2$ the top class already descends.\par

For odd $\ell$ we can do better. Adjoin $i$ to $\Z_\ell$ if necessary. This faithfully flat extension splits the two eigenlines of $\iota$ integrally since $2i$ is a unit. In degrees two and four the balanced lattices become\par
\dispeq{L_i\otimes L_i,\qquad \bigwedge^2 L_i\otimes\bigwedge^2 L_i,}{}

with coefficients understood. Cup product on two degree-two terms is exterior multiplication on the two pairs of like eigenlines, up to a fixed sign. It has an equivariant section by antisymmetrizing and dividing by two in each pair. It therefore suffices to handle invariant tensors in $L_i^{\otimes4}$.\par

Work over the effective good group $C_u$. Tensors involving a regular block are sums of induced modules, so their invariants are norms. Norms give cycles by transfer. For the other terms use the star and $I_u$, writing $I=I_u$.\par

For a lattice $V$ over the coefficient ring, tensor the augmentation sequence with $V$. The middle term is induced from the identity subgroup. The boundary in cyclic Tate cohomology gives a natural isomorphism\par
\dispeq{\widehat H^j(C_u,V)\simeq\widehat H^{j+1}(C_u,I\otimes V).}{}

Here degree zero means invariants modulo norms and degree $-1$ is the norm kernel modulo differences, with period two. For the coefficient ring $O$ with trivial action we have\par
\dispeq{\widehat H^0(C_u,O)=O/uO,\qquad\widehat H^{-1}(C_u,O)=0.}{}

Odd tensor powers of $I$ thus have only norms as invariants. On $I^{\otimes2}$ take an invariant representative $\beta$ of the double boundary of $1$. Then $\beta\otimes\beta$ generates the degree-zero group for $I^{\otimes4}$ modulo norms. Indeed the equivariant map $O\to I^{\otimes2}$, $1\longmapsto\beta$, sends the generator to a generator on degree-zero Tate cohomology. Apply naturality of the double boundary to this map.\par

Number the two eigenlines $1,2$. Before taking the two exterior products the four slots have order $1,2,1,2$. The map up to overall sign is\par
\dispeq{a_1\otimes b_1\otimes a_2\otimes b_2\longmapsto(a_1\wedge a_2)\otimes(b_1\wedge b_2).}{}

With four $I$ factors the representative above is already a product of invariant degree-two tensors. With two $I$ factors in like eigenlines the two remaining stars belong to the other eigenline and wedge to zero. Otherwise group the two $I$ factors together and the stars together, reordering the two like eigenlines as necessary. This changes only the sign of the exterior product. Again we have a product of invariant divisors. Four stars give zero. Invariant divisors descend by the local Picard assertion above, so faithful flatness proves the odd-prime assertion.\qed\par

This accounts for every mixed class. Section 10.5 uses the same argument at odd primes over number fields. Proposition 14 bounds the remaining pure term at two.\par

\section*{8. A splitting in unramified degree three}

Take a number field $F$ or a finite extension $F/\Q_p$. The latter case includes $\ell=p$. For $m=\ell^a$ put\par
\dispeq{U_m=H^3_{\rm nr}(F(A)/F,\Z/m(2)),\qquad U=\operatorname{colim}_a U_{\ell^a}.}{}
The group $U$ uses $\Q_\ell/\Z_\ell(2)$ and includes the image of constants. For the transitions take multiplication by $\ell$ between successive reductions of the integral twist $\Z_\ell(2)$.\par

{\bol The comparison needed here.} If a geometric fixed class has order $m$ modulo cycles, a cycle realizes its multiple by $m$. Its arithmetic class modulo $m$ could still be nonzero in the kernel of geometric restriction. A projector will remove that ambiguity. In the other direction an unramified class supplies a cycle modulo $m$ with zero arithmetic class. We can divide the geometric class by $m$, unambiguously in the free geometric lattice.\par

More precisely, write $\partial_x$ for the residue at $x\in A^{(1)}$. We use the subgroup\par
\dispeq{U_m=\ker\bigg(H^3(F(A),\Z/m(2))\to\bigoplus_{x\in A^{(1)}} H^2(\kappa(x),\mu_m)\bigg),}{}
where the arrow has components $\partial_x$. The points here have codimension one on $A/F$. Vertical divisors on an arithmetic model impose no conditions. In particular at a $p$-adic place the coefficient $p$ is invertible at all these points.\par

\nftheorem{Proposition 10.}{Let $e$ be an idempotent in $\CH^{\dim A}(A\times A)\otimes\Z_\ell$ acting as zero on geometric cohomology in degrees below four with $\Z/\ell^a$ coefficients for every $a$. Then the torsion subgroup of $eM_\ell(A/F)$ is a direct summand of $U$ and of $U/\operatorname{Div}(U)$, where $\operatorname{Div}(U)$ is the maximal divisible subgroup.}

The finite-level argument below constructs a surjection onto this torsion without requiring finiteness of arithmetic cohomology over a number field. The section will depend on choices.\par
{\bol Correspondence convention.} Put $g=\dim A$. At level $m$ reduce $e$ modulo $m$. The action on arithmetic cohomology is pullback by the first projection, cup with the arithmetic class $\cl_m(e)$, then trace along the second projection. In particular\par
\dispeq{e_*\cl_m(z)=\cl_m(e_*z)\qquad(z\in\CH^2(A)\otimes\Z_\ell).}{}
Indeed both projections are smooth proper. On the smooth projective product over the infinite field $F$, use Chow's moving lemma [FL, Theorem 3.1] to arrange proper intersection. The dimensions $2g-2,g$ sum to at least $2g$ for $g\ge2$, and $\CH^2(A)=0$ otherwise. Flat pullback, intersection of properly meeting cycles, proper pushforward and rational equivalence are compatible with arithmetic cycle classes [Sch, Lemmas A.20--A.24], reduced to finite coefficients. We need idempotence on cycles and the formula above.\par

\nfproof{Proof.}{Use the coniveau spectral sequence on $A$ over $F$ [BO, \S{}3], with purity [G]. All residue fields of points have characteristic zero. For $\Z/m(2)$ its first page is}
\dispeq{E_1^{p,q}=\bigoplus_{x\in A^{(p)}} H^{q-p}(\kappa(x),\Z/m(2-p)).}{}

In row two the map from column one to column two is the divisor map modulo $m$. Indeed the source uses $H^1(\kappa(x),\mu_m)=\kappa(x)^\times/\kappa(x)^{\times m}$. Residues are valuations with branch degrees from normalization. Thus $E_2^{2,2}=\CH^2(A)/m$ and $E_2^{0,3}=U_m$. Only $d_2$ can enter the former or leave the latter on this and subsequent pages. For example, any differential of longer length entering $(2,2)$ would have negative source column. Any one leaving $(0,3)$ with length at least three lands below the diagonal. Since $p>q$ gives zero, $E_\infty^{2,2}$ is the last filtration piece in degree four and $E_\infty^{0,3}$ is the edge image of arithmetic degree three. The resulting exact sequence is\par
\dispeq{H^3_{\et}(A,\Z/m(2))\to U_m\xrightarrow{d_2}\CH^2(A)/m\xrightarrow{\cl_m}H^4_{\et}(A,\Z/m(2)).}{(10)}

The last map is the arithmetic cycle class by purity. Compare [CTK, \S{}3.2, PDF p. 17], where this finite-coefficient sequence is stated over a field with $m$ invertible, before the specialization to finite fields. We still need to compare with geometric restriction.\par

For $u\in U_m$ lift $d_2u$ to $z\in\CH^2(A)\otimes\Z_\ell$. This uses the tautological identification\par
\dispeq{(\CH^2(A)\otimes\Z_\ell)/m=\CH^2(A)/m.}{}

Reduction and (10) give $\cl(z)=m\xi$ in geometric cohomology. Here reduction in geometric degree four has kernel $mT^2_\ell(A)$, and torsion-freeness makes $\xi$ unique, hence fixed. A change of lift adds a cycle class to $\xi$. Applying the projected correspondence preserves the cycle image and makes $m[e\xi]=0$ in $eM_\ell$. We obtain a homomorphism\par
\dispeq{U_m\longrightarrow(eM_\ell)[m],\qquad u\longmapsto[e\xi].}{}

This is additive and compatible with transitions. By naturality of coniveau and purity, on the Chow term in (10) the transition sends $z\bmod m$ to $\ell z\bmod\ell m$. Both twists have been removed at a codimension-two point. Dividing the new geometric class by $\ell m$ therefore gives the same $\xi$. Residues have finite support and filtered colimits are exact. We obtain\par
\dispeq{U\longrightarrow (eM_\ell(A/F))_{\rm tors}.}{}
No action on $U$ by an arbitrarily chosen representative of a correspondence is required.\par

Conversely, lift a member of $(eM_\ell)[m]$ to a fixed geometric class and apply $e$ to obtain $\xi=e\xi$. Write $m\xi=\cl(z)$ with $e_*z=z$ by applying $e$ to a representative. Then $\eta=\cl_m(z)$ is fixed by $e_*$ and restricts to zero. Put $\Lambda=\Z/m$ and $K_A=Ra_*\Lambda(2)$ for $a:A\to\operatorname{Spec} F$. Hochschild--Serre is the hypercohomology spectral sequence\par
\dispeq{H^a(F,H^b_{\et}(\bar A,\Z/m(2)))\quad\Longrightarrow\quad H^{a+b}_{\et}(A,\Z/m(2))}{}

Let $a_2$ be the structure map of $A\times A$. In the derived category on $\operatorname{Spec} F$ use the composite\par
\dispeq{K_A\xrightarrow{\pi_1^*} Ra_{2*}\Lambda(2)\xrightarrow{\cup\,\cl_m(e)}Ra_{2*}\Lambda(g+2)[2g]\xrightarrow{\operatorname{Tr}_{\pi_2}}K_A.}{}
The middle arrow uses the arithmetic cycle class, the last the derived trace [SG, XVIII, (2.13.1)--(2.13.2)]. Shifts and twists cancel. Derived global sections give the arithmetic action. By base change for pullback, cup and trace, $H^b$ of the geometric stalk gives the geometric action.\par

Functorial truncation of this composite preserves the filtration\par
\dispeq{F^j=\operatorname{im}\big(H^4(F,\tau_{\le 4-j}K_A)\to H^4(F,K_A)\big).}{}
Put $K_b=\tau_{\le b}K_A$. Since $K_4$ gives all of degree four, the triangle with fibre $K_3$ and quotient $H^4(K_A)[-4]$ identifies $F^1$ with the restriction kernel. For $b=3,2,1,0$ the action kills $H^b(K_A)[-b]$. Exactness thus sends the image from $K_b$ into that from $K_{b-1}$. Four iterations reach zero since $K_{-1}=0$, even at real places at two. Thus $\eta=0$ by fixedness and $z\bmod m$ is a $d_2$-image by (10).\par

The target torsion is finite because $M_\ell$ is a quotient of a finitely generated $\Z_\ell$-module. For each cyclic summand lift a generator of order $m$ in $U_m$ by the preceding paragraph. Its image in $U$ has order at most $m$ by coefficients and at least $m$ by projection. Choosing these lifts splits the surjection. The projection kills the maximal divisible subgroup, so the same section composed with the quotient splits there too. The arithmetic degree-three image, including constants, maps to zero by (10).\qed\par

For Theorem A let $o_\nu$ set a factor to zero as in \S{}7. Write $\nu\in ij$ if $\nu$ is one of the four factors of the pair. Use the sum of projectors\par
\dispeq{e=\sum_{i<j}\bigg(\prod_{\nu\in ij}(1-o_\nu^*)\bigg)\bigg(\prod_{\nu\notin ij}o_\nu^*\bigg).}{}
These are mutually orthogonal idempotents since the maps commute and each pair of distinct terms has complementary factors. Every term needs four positive degrees by \spelling{Künneth}, so the lower rows vanish at every level. The projector fixes each triangle, which suffices by the character surjection over \emph{every} number field. This proves the splitting of Theorem A. On a local pair use $e_+$ for the torsion of (5), even when $R>0$.\par

Kahn [Ka, Theorem 1.1] treats the torsion of an arithmetic cokernel in continuous cohomology. The finite Galois cohomology hypothesis of [CTK, Theorem 2.2] fails for number fields since $F^\times/F^{\times\ell}$ is infinite by valuations. The splitting here determines only a summand of the reduced unramified group.\par

\section*{9. A fourfold at three}

Take $d=2$, $t=8$. Use smooth projective models of\par
\dispeq{E_\pm:\ y^2=d^{\pm1}x^3+1,\qquad E^{\prime}_-:\ -3y^2=d^{-1}x^3+1,}{}
\dispeq{H_\pm:\ Z^2=(d^{\pm1}w^3+1)(d^{\pm1}t^6w^3+1).}{}

Mark the elliptic curves at infinity and the genus-two curves at $P_+=(0,1)$. Put $P_-=(0,-1)$, $J=\Jac(H_+)$, $P=E_+\times E^{\prime}_-$ and $A^{\prime}=P\times J$.\par

\nftheorem{Theorem B.}{For $k=\Q$ and $k=\Q_7$ one has $D(A^{\prime}_k/k)\simeq\Z/3$. Over both fields $M^r_\ell(A^{\prime}_k/k)$ is $\Z/3$ for $(r,\ell)=(2,3)$ and zero for every other pair. No cycle over $\Q_7$ matches the generator even in geometric cohomology modulo three. In each case the order-three group splits off relative unramified degree three with $\Q_3/\Z_3(2)$ coefficients, also modulo the maximal divisible subgroup.}

This attains the lower bound in Proposition 1 for failure at some odd prime. The repeated cubic field in Corollary 7 uses dimension six. Both this fourfold and the one in \S{}1.2 are products over $\Q$ of Jacobians of pointed curves. Compare [SS, Theorem 5.3] in codimensions one and three.\par

\subsection*{9.1  A test on four curves}

Let $b$ be the positive real root of $b^3=4$, $\zeta$ a primitive cube root of unity and $K^{\prime}=\Q(b,\zeta)$. For $i$ modulo three let $\phi_i:E_+\to E_-$ and $\psi_i:H_+\to H_-$ multiply $x$ and $w$, respectively, by $\zeta^i b$ and preserve the ordinate. Call the mixed graph classes $D_i,J_i$ after removing the two marked axes.\par

Each list sums to zero in cohomology. Identify the two source and target curves in a pair by the index-zero isomorphism. The sum of the graphs is the pullback of the diagonal on the rotation quotient. Over the free locus the fibre product is the disjoint union of the three graphs. The finite quotient maps allow no additional curve supported over a branch point. Both quotients have genus zero, the second being a conic in $w^3,Z$ with a rational point. The mixed diagonal vanishes there. Consequently\par
\dispeq{\Theta=D_0\boxtimes J_1-D_1\boxtimes J_0}{}

is fixed by simultaneous rotation and negated by conjugation fixing $b$. At seven $\zeta$ is rational locally and the only nonzero cubes in $\F_7$ are $\pm1$. Thus $K^{\prime}$ gives an unramified cubic there.\par

Apply Lemma 5 with $X=E_+\times E_-$, $D=H_-$, $Y=H_+$ and points $P_+,P_-$. Modulo seven the six nonzero abscissas give three cubes of each sign. The good curves have $3,9$ points. Their polynomials $T^2-5T+7$ and $T^2+T+7$ have no common root in characteristic zero, so the twisted mixed summand has no integral fixed vector. The polynomials nevertheless coincide modulo three.\par

Use the finite double cover of the projective $w$-line over $\Z_7$, with the chart at infinity given by $1/w,Z/w^3$. On $H_-$ put $T=d^{-1}w^3+1$, $\epsilon=t^6-1$. Because $t^3-1=7\cdot73$ and $7\nmid t^3+1$, we have $v_7(\epsilon)=1$. Then\par
\dispeq{Z^2=T((1+\epsilon)T-\epsilon).}{}

The components $C_\pm:Z=\pm T$ are disjoint and smooth at infinity. They meet at the three simple roots of $T$ where $T$ is a local parameter on the base line. Write $B=(1+\epsilon)^{1/2}$ in $\Z_7$. The product of $BT-\epsilon/(2B)+Z$ and $BT-\epsilon/(2B)-Z$ equals $\epsilon^2/(4B^2)$. Thus the strict local equation after rescaling is $UV=7^2$. Blow up the reduced singular locus over $\F_7$. In the $U$-chart we get $7=Ua$, $V=Ua^2$, and likewise in the $V$-chart. The middle chart has $uv=1$. The model is regular with one bridge $B_i$ per crossing, meeting both main components transversely once.\par

The fibre is reduced, as the outer chart equation shows. It has intersection zero with each component. Thus the diagonal of its intersection matrix $M$ in the order $C_+,C_-,B_0,B_1,B_2$ is $(-3,-3,-2,-2,-2)$. Frobenius fixes the first two components and permutes the last three. Use the invariant row of weights\par
\dispeq{\omega=(2,0,1,1,1),\qquad \omega M=(-3,3,0,0,0).}{}

The sections at $w=0$ on the curve, where $T=1$, meet opposite main components with multiplicity one. Their difference has weighted degree two modulo three.\par

On $\Theta$, subtraction at the two points gives\par
\dispeq{(D_0-D_1)\boxtimes([P_+]-[P_-]).}{}

Indeed each $\psi_i$ fixes the marked coordinates and the axes cancel. Up to an isomorphism $D_0-D_1$ acts by one minus the cubic rotation. Its degree is three by the fixed points over zero and infinity. It cannot kill all of $E_+[3]$. The mixed tensor is therefore nonzero modulo three by duality, so an integral functional takes value one on it. Extend by zero on the two axes. This kills integral invariants. The graph cycle lifts $\Theta$ over the unramified cubic inside $L$. Lemma 5 now gives value two, ruling out even a geometric congruence modulo three with a local cycle.\par

\subsection*{9.2  An integral lift to the abelian variety}

Use the rational isomorphism\par
\dispeq{I:H_-\longrightarrow H_+,\qquad (w,Z)\longmapsto (1/(t^2w),dZ/(t^3w^3)).}{}

Substitution gives\par
\dispeq{u_i=I\psi_i,\qquad u_i(w,Z)=\left(\frac{1}{t^2\zeta^i b w},\frac{Z}{dt^3w^3}\right).}{}

The second application leaves $Z$ unchanged because $b^3=d^2$. Thus $u_i$ is an involution. The two fixed abscissas satisfy $w^2=1/(t^2\zeta^i b)$, so $dt^3w^3=\pm1$. Neither is a branch point and only the positive sign fixes the two points above it. Zero and infinity are exchanged. For the degree-two quotient $h_i:H_+\to C_i$ we obtain $2=2(2g(C_i)-2)+2$ by Riemann--Hurwitz. Mark this genus-one curve at $h_i(P_+)$. For the induced map $q_i:J\to C_i$ and the Abel map $j$ based at $P_+$ put\par
\dispeq{\theta=[j(H_+)],\qquad L_i=q_i^*[0],\qquad W_i=L_i-\theta.}{}

On $H_+\times H_+$ let $s(R,S)=j(R)-j(S)$. Under the integral Abel isomorphism in degree one, pullback sends a class to the difference of its two copies. The mixed component of $s^*$ in degree two is therefore\par
\dispeq{a\wedge c\longmapsto-a\otimes c+c\otimes a.}{}

Keeping one ordering of each basis pair gives an integral left inverse up to sign.\par

The pullback of $L_i$ is the diagonal plus the graph of $u_i$, by the double cover. For $\theta$ the condition is $R+P_+\sim S+T$ for some $T$. Off the unique moving pencil in degree two the effective divisors must be equal, giving the diagonal or $S=P_+$. In the pencil one gets $R=\iota_{\rm hyp}(P_+)$, with $\iota_{\rm hyp}$ the hyperelliptic involution. These three curves exhaust the support. General slices in both directions have degree two by adjunction and translation, so each component has multiplicity one.\par

Hence the mixed pullback of $W_i$ is the mixed graph of $u_i$. Their sum vanishes by \S{}9.1 after applying $I$ on the second curve. The integral injection gives $\sum_i W_i=0$ in cohomology. No division by two occurs.\par

Transport $E_-$ to $E^{\prime}_-$ by dividing $y$ by $1+2\zeta=\sqrt{-3}$. Write $A_i$ for the transported $D_i$. Set\par
\dispeq{\Xi=A_0\boxtimes W_1-A_1\boxtimes W_0.}{}

Rotation fixes $\Xi$. Conjugation sends $A_i$ to $-A_{-i}$ and $W_i$ to $W_{-i}$, also fixing $\Xi$. Here the minus sign is inversion on the twisted elliptic factor. These operations generate $\Gal(K^{\prime}/\Q)$.\par

At seven the twist splits. Pull $\Xi$ back by $s$ on the last factor, undo the two identifications using $I$ and the elliptic isomorphism, and project to degree one on each curve. The projectors subtract the two extremal pointed correspondences from each diagonal. All operations preserve local cycles, including modulo three. The result in geometric cohomology is $\Theta$, independently of the base points used for the projectors. Thus $\Xi$ cannot be realized even modulo three over $\Q_7$.\par

Conversely transfer a representative of $A_1\boxtimes W_2$ from $K^{\prime}$ to $\Q(b)$. Adding the classes of its two conjugates gives\par
\dispeq{A_1\boxtimes W_2-A_2\boxtimes W_1=A_0\boxtimes W_1-A_1\boxtimes W_0=\Xi.}{}

Here $W_2=-W_0-W_1$ and likewise for the $A_i$. Transfer to $\Q$ realizes $3\Xi$. Using only the degree-six transfer would leave an ambiguity at two.\par

\subsection*{9.3  The fixed lattices}

For $\ell\ne7$ use a place over seven in $K^{\prime}$, and for $\ell=7$ a place over 73. Over $K^{\prime}$ the surface $P$ is an elliptic square with good ordinary reduction there. Indeed $p\equiv1\bmod3$, and the Hasse coefficient of $(x^3+1)^{(p-1)/2}$ is nonzero by the binomial formula. The root ratio has nonzero slope, so the roots remain distinct under all positive powers. Twisted degree two on $P$ has at most four invariant dimensions.\par

Put $x=t(b^2/2)w$, where $(b^2/2)^3=d$. The curve and its involution become\par
\dispeq{Z^2=x^6+Bx^3+1,\quad B=t^3+t^{-3},\quad u_0(x,Z)=(1/x,Z/x^3).}{}

The functions $U=x+1/x$, $V=Z(x+1)/x^2$ separate general orbits and satisfy\par
\dispeq{V^2=(U+2)(U^3-3U+B).}{}

Put $a=B-2$, $z=1/(U+2)$, $X=az$, $Y=aVz^2$. This gives\par
\dispeq{Y^2=X^3+9X^2-6aX+a^2,\quad c_4=144(2B+5),\quad\Delta=-432a^3(B+2).}{}

It follows that\par
\dispeq{j(C_0)=\frac{-6912(2B+5)^3}{(B-2)^3(B+2)}.}{}

Since $a=(t^3-1)^2/t^3$ and $t^3-1=7\cdot73$, we have $v_p(a)=2$ and both $B+2$ and $2B+5$ are units at the two primes. With $v_p(p)=1$, this gives $v_p(j(C_0))=-6$. Thus $C_0$ is potentially multiplicative.\par

Let $\rho$ rotate $x$ by $\zeta$. Then $\rho+\rho^{-1}=-1$ in degree one by the quotient relation. The operator $\rho-\rho^{-1}$ squares to $-3$ and exchanges the two eigenspaces of $u_0$, which conjugates rotation to its inverse. The plus space comes from $C_0$. Thus over $K^{\prime}$ the rational $H^1(J)$ is two copies of $H^1(C_0)$. The automorphisms preserve the principal polarization and the relation holds in endomorphisms by faithfulness on degree one. Compare [BHSV, Proposition 2.9] for a stronger product statement.\par

At the chosen place away from $\ell$, after finite extension Lemma 2's argument excludes odd Jacobian degree and leaves only three determinant copies in degree two on $J$. The rank bound in twisted degree four is $2+4\cdot3=14$ over $K^{\prime}$ for every $\ell$. At $\Q_7(b)$ this proves the same bound when $\ell\ne7$.\par

For the local coefficient $\ell=7$ pass to a finite extension with split multiplicative reduction on $C_0$. Apply \S{}7.3 to the good ordinary elliptic square and the rational Tate square on $J$. The good filtration splits by the cubic automorphism. Its two characters give at most four balanced classes on $P$. Odd good degree is excluded by $\psi$. For middle degree on each side, (7) retains just the three determinant copies on $J$ even after tensoring with good degree two. Thus the same bound holds at seven. All these bounds persist under further finite extension.\par

On $P$ the two origin divisors are a unimodular pair orthogonal to $A_0,A_1$. The latter have diagonal intersections $-2$ and mutual intersection one, by self-intersection of graphs and degree three of their difference. On $J$ we have\par
\dispeq{\theta^2=2,\quad L_i^2=0,\quad\theta L_i=2,\quad L_i L_j=3\quad(i\ne j).}{}

Use adjunction, pullback from a curve, the degree of $h_i$, and $\sum_i L_i=3\theta$. Intersecting this last identity with each $L_j$ gives the three pairwise sums six, hence all three intersections are three. The lattices on $P$ and on $J$ (basis $\theta,W_0,W_1$) have absolute Gram determinants 3 and 6. Each is saturated separately since a proper index contributes its square. Their tensor is primitive by taking complements on the two factors. Adding the two top classes exhausts the rank fourteen.\par

\subsection*{9.4  Descent}

The two top classes and the two origins times $\theta$ descend. A single rotation module on the $A_i$ or $W_i$ has no invariants. In their tensor set\par
\dispeq{(a,b^{\prime},c,d^{\prime})=(A_0 W_0,A_1 W_0,A_0 W_1,A_1 W_1),}{}

omitting external product signs. Rotation gives $d^{\prime},-c-d^{\prime},-b^{\prime}-d^{\prime},a+b^{\prime}+c+d^{\prime}$ in order. Its fixed coordinates are $(r+s,r,s,r+s)$, with basis\par
\dispeq{u=a+b^{\prime}+d^{\prime},\qquad v=a+c+d^{\prime}.}{}

The four norm columns in this basis are $(1,1),(1,-2),(-2,1),(1,1)$. Their minors have gcd three and the row $(1,-1)$ annihilates them modulo three but detects $\Xi=v-u$. Over $\Q_7$ the cubic transfers give these columns. The local test proves exactness at three.\par

Globally conjugation sends $u,v$ to $-v,-u$, leaving exactly $\Z_\ell\Xi$ even at two. Thus the global fixed rank is five and the local fixed rank is six at every prime. The cubic transfer and the local lower bound prove the cohomological claims in degree four. The rank bound holds after any finite extension of either splitting field. The exhibited geometric lattice is primitive and its intersection pairing has nonzero determinant, by the two surface calculations and the top pair. As in \S{}7.1, spreading geometric cycles back to $\bar\Q$ gives the same integral lattice over $\bar\Q_7$. Nondegeneracy identifies it with the geometric numerical lattice in both cases. The same descent then proves both assertions for $D$. In degrees two and six rotation leaves just the origins on $P$ and $\theta$ on $J$, multiplied in degree six by the other top class. These descend over both fields. The extremes use the fundamental class and origin.\par

For the unramified assertions use Proposition 10 at three with the degree-one projectors on the two elliptic curves and\par
\dispeq{(1+[-1]^*)/2-\pi_0-\pi_4}{}

on $J$. The extremal projectors from the origin commute with inversion. By the exterior algebra description the resulting product kills lower geometric degrees at each finite level and fixes $\Xi$. This proves Theorem B.\qed\par

\section*{10. A factor with complex multiplication}

The elliptic hypotheses in Theorem A affect the answer. Use a totally real cyclic field $K/\Q$ of degree $n\ge2$ twice. Let $p>3$ be inert, prime to $n$ and one modulo four. For example take the degree-$n$ subfield at a prime conductor $q\equiv1\bmod 2n$ and choose $p$ primitive modulo $q$ and one modulo four by Dirichlet's theorem. Put\par
\dispeq{C\colon y^2=x^3-x,\qquad D_0=E(p^n),\qquad X=C\times C^0,\qquad Y=D_0\times D_0^0.}{}

\nftheorem{Theorem C.}{The entire codimension-two defect over $\Q$ is}
\dispeq{M_\ell(X\times Y/\Q)\simeq\Z_\ell/n\Z_\ell\oplus(\Z_\ell/2\Z_\ell)^{b(n)},}{}
\dispeq{b(n)=\frac{1}{n}\left(\binom n4+\mathbf1_{2\mid n}\,\binom{n/2}{2}-\mathbf1_{4\mid n}\,\frac n2\right).}{(11)}

\nfcontinue{The second summand is the defect on $X$ alone. The integral numerical defect $D((X\times Y)/\Q)$ is $\Z/n\oplus(\Z/2)^{b(n)}$.}

Here $\mathbf1_{m\mid n}$ denotes the indicator of divisibility. We have $b(n)=0$ through four, $b(5)=1$ and $b(6)=3$. For $n=2$, $K=\Q(\sqrt5)$ and $p=13$ there is one global order-two defect, while the whole local group at two has two copies by \S{}7.4. For $n=5$ there is a real obstruction at two even though the splitting field of the coordinate action has odd degree.\par

The proof combines a real parity condition with the integral descent of line bundles. Section 10.5 treats every intermediate real field and compares it with its extension by $i$.\par

\subsection*{10.1  The exterior quotient}

Use the multiplicative place $p$ for $D_0$ or, if $\ell=p$, a prime dividing $1+432p^n$. Such a prime is at least five, distinct from $p$, and $C$ is good there. Lemma 2 leaves only determinants on $D_0$. For $C$ use any prime $p^{\prime}\equiv1\bmod4$ away from $\ell$, passing to a residue extension if necessary. The reduction is ordinary by the Hasse coefficient. Frobenius commutes with $\iota(x,y)=(-x,iy)$ and its root ratio has infinite order.\par

In an eigenbasis for $\iota$ over a coefficient splitting field, only words with equal numbers from the two eigenlines survive after twisting. Complex conjugation fixes $K$ and exchanges these lines. In twisted degree two this leaves the determinant. In degree four on four distinct slots the six balanced words fall into three complementary pairs. A repeated slot reduces the calculation to determinants.\par

Thus \S{}4 still treats the pure part on $Y$ and the mixed part. The single mixed triangle has exact order $n$ by Proposition 6's test at $p$. It uses only ordinarity on the good side and the primitive ordinary graph. Only the pure part on $X$ needs a new calculation. Write $G=\Gal(K/\Q)$,\par
\dispeq{L=\Z\star\oplus I,\qquad B=(\bigwedge^4 L)^G.}{}

Take a Gaussian basis $x,y=\iota^*x$ of $H^1(C(\C),\Z)$. This is possible because the module over $\Z[i]$ is torsion-free of rank one. Use Betti comparison and $x\wedge y$ for the twist. Project the $G_K$-fixed classes in $T^2_\ell(X)$ to their all-$x$ coefficient in $\bigwedge^4 L\otimes\Z_\ell$. This projection is equivariant for the coordinate action. Indeed diagonal scalars on the two eigenlines cancel against the twist on balanced words, and any line exchange differs from complex conjugation by such a diagonal action. Since $K$ is totally real, $G_K$ includes conjugation. Each fixed tensor is balanced and fixed by the exchange. On the elliptic part any lift of a coordinate permutation therefore acts trivially. The rational verification suffices for the integral map.\par

For integral maps $u,v$ let $\gamma(u,v)$ be the normalized diagonal class with $\iota$ on the second input. Up to overall sign its tensor is\par
\dispeq{x_u\wedge x_v+y_u\wedge y_v.}{}

It is alternating in the maps and conjugation changes its sign. Products of two such classes over $K(i)$ give $G_K$-fixed lifts of the exterior basis with unit coefficients. The primitive determinant lattice $W(L)$ lies in the kernel, as each of its products uses a $y$. It has the full rank of this kernel, since only the patterns on four distinct slots increase in rank, from two to three. Thus it is the whole kernel at every prime. We must still check surjectivity after taking $G$-invariants.\par

\subsection*{10.2  Fixed lifts}

For indices modulo $n$ put\par
\dispeq{c_a=\sum_i e_i\wedge e_{i+a}\in\bigwedge^2 I,\qquad w_a=\frac{c_a\wedge c_a}{2}\in\bigwedge^4 I.}{}

The first inclusion follows by contraction with augmentation. The second follows by pairing the two orders of distinct two-forms in a basis.\par

\nftheorem{Lemma 11.}{The lattice $B$ is generated by norms from $\bigwedge^4 L$ and the elements $w_a$. Each generator has a lift to the fixed geometric cohomology over $\Q$.}

\nfproof{Proof.}{Write $\sigma$ for the shift and $N_G$ for the group norm. Use cyclic Tate cohomology, so $\widehat H^0$ is invariants modulo norms and $\widehat H^{-1}$ is $\ker N_G/(\sigma-1)$, with period two. Contraction gives exact sequences}
\dispeq{0\longrightarrow\bigwedge^j I\longrightarrow\bigwedge^j P\longrightarrow\bigwedge^{j-1}I\longrightarrow0.}{}

Explicitly the last map is contraction by augmentation,\par
\dispeq{\partial(v_1\wedge\cdots\wedge v_j)=\sum_{r=1}^j(-1)^{r-1}\epsilon(v_r)v_1\wedge\cdots\wedge\widehat{v_r}\wedge\cdots\wedge v_j.}{}

Adjoin $e_0$ to a basis of $I$ to see exactness. Each orbit on $j$-sets contributes by Shapiro for the stabilizer, acting on $\Z$ by the sign it induces on the set. A stabilizer of order $s$ with positive action gives $\Z/s$ in degree zero and zero in degree $-1$. With nontrivial sign it gives zero and $\Z/2$ respectively, by the cyclic formulas. Free orbits contribute zero. For $I$ the two groups in degrees $0,-1$ are $0,\Z/n$, respectively, the latter generated by $e_1-e_0$.\par

For pairs the only nonfree orbit consists of opposite pairs if $n=2m$. The stabilizer acts by sign. Its degree $-1$ term of order two maps injectively to $\Z/n$, since $e_0\wedge e_m$ contracts to $e_m-e_0$, representing $m$. Its degree zero term vanishes. Exactness gives\par
\dispeq{\widehat H^{-1}(\bigwedge^2 I)=0,\qquad \widehat H^0(\bigwedge^2 I)=\Z/(n/\gcd(n,2)).}{}

The boundary lifts $e_1-e_0$ to $e_0\wedge e_1$ and takes its norm $c_1$. Likewise $[c_a]=a[c_1]$, since $e_a-e_0$ is the sum of $a$ consecutive differences and they agree in coinvariants.\par

For triples the only possible nonfree orbit is the cosets of the subgroup of order three, with positive sign. Its degree zero term maps injectively to the preceding cyclic group. The sum over distinct cosets contracts to $c_{n/3}$ of order three. Its degree $-1$ term is zero. Thus $\widehat H^0(\bigwedge^3 I)=0$, treating the $\star$ contribution to $B$.\par

The same sequence gives a surjection $\widehat H^0(\bigwedge^2 I)\to\widehat H^{-1}(\bigwedge^3 I)$ by periodicity. Hence the kernel of\par
\dispeq{\widehat H^0(\bigwedge^4 I)\longrightarrow\widehat H^0(\bigwedge^4 P)}{}

is generated by the double boundary of $c_1$. Lift it to $e_0\wedge c_1$, take the difference $(e_1-e_0)\wedge c_1$, lift this to $e_0\wedge e_1\wedge c_1$ and take the norm. The result is $c_1\wedge c_1=2w_1$.\par

A four-set stabilizer of order four acts by sign and contributes no degree zero term. For $n=2m$ a stabilizer of exact order two acts positively and gives one $\Z/2$ per orbit. Representatives are\par
\dispeq{\{0,a,m,m+a\},\qquad 1\le a<m/2.}{}

The coefficient of $w_a$ here is $\pm1$ from the two directed step-$a$ edges separated by $m$. A second matching of that step would require $2a=m$, the excluded order-four case. Any other such set supporting that step has the same distance up to sign modulo $m$, hence belongs to this orbit. Thus each generator is hit separately.\par

Lift a norm by summing translates of a product of two $\gamma$'s. Lift $w_a$ by $\gamma(c_a)^2/2$, integral in the cohomology exterior algebra and fixed since conjugation changes the sign before squaring. Here $\gamma$ extends to $\bigwedge^2 I$ using actual maps via the inverse difference isomorphism of \S{}3.2. These are lifts in cohomology.\qed\par

\subsection*{10.3  The real lower bound}

Over $\R$ we have $X\simeq C^n$. We may choose $x$ restricting to a generator on the identity circle and $y=\iota^*x$ restricting to zero. Indeed on the square period lattice complex conjugation is ordinary conjugation times a Gaussian unit. The units $\pm i$ give one fixed circle, since the fixed congruence is $s=\pm t\bmod\Z$ in real coordinates $(s,t)$. Here the real cubic has two components. For the remaining units $\pm1$, interchange the axes if needed. Their dual basis has the asserted restriction.\par

For a real codimension-two cycle the Kahn--Krasnov formula [BW, Theorem 1.18] with $k=i=2$ identifies the fourth component of its equivariant class with $\operatorname{Sq}^2$ of its real degree-two class. This component is the restriction of the reduced complex class, by forgetting equivariance on the fixed locus. It is a square and vanishes on a torus, whose mod-two cohomology is an exterior algebra generated in degree one.\par

Identify the cohomology in degree one on the identity real torus with $L$ via pullback from the identity circle of $C$. Then $x_u$ restricts to $u$ while $y_u$ restricts to zero. Thus for a cycle $z$ and the inclusion $j_{\R}$ of that torus, restriction gives\par
\dispeq{(\operatorname{pr}_{xxxx}\cl(z))\bmod2=j_{\R}^*(\cl(z)\bmod2)=0\quad\mathrm{in}\quad \bigwedge^4 L\otimes\F_2.}{}

The fixed lattice $B$ is saturated in $\bigwedge^4 L$, so cycles over $\Q$ project into $2B$.\par

\subsection*{10.4  Realizing the even lattice}

Transfer from $K(i)$ realizes twice a norm, since conjugate products of two $\gamma$'s have the same cohomology class. To obtain twice a divided square we need a bundle descent assertion.\par

\nftheorem{Lemma 12.}{Every $c\in(\bigwedge^2 I)^G$ gives a line bundle on $X_{\Q(i)}$ with Chern class $\gamma(c)$.}

\nfproof{Proof.}{Write $\Gamma(u,v)$ for the pullback of the normalized diagonal bundle by $(u,\iota v)$ over $K(i)$, using additive notation. The biextension law gives bilinearity. Symmetry of the normalized diagonal and $\iota^\dagger=-\iota$ give $\Gamma(v,u)=-\Gamma(u,v)$. Skew symmetry allows a nonzero diagonal. In fact}
\dispeq{\Gamma(u,u)=u^*T,\qquad T=\mathcal O_C([(0,0)]-[0_C]).}{}

The kernel of $1-\iota$ consists of the origin and $(0,0)$. Normalization subtracts twice the origin. Thus $T$ has exact order two. The assignment $u\longmapsto u^*T$ is additive since $T$ is in $\Pic^0$. Restriction to the individual coordinate curves of a split basis detects every coefficient modulo two. This gives an equivariant injection of $I/2I$ into the bundle classes.\par

Lift a wedge expression for $c$ to a sum $D^{\prime}$ of the bundles $\Gamma(u,v)$. Since diagonals generate the relations defining the exterior square, $(\sigma-1)D^{\prime}$ belongs to this copy of $I/2I$. Here $\sigma$ fixes $i$, possible since $K$ is totally real.\par

Let $\lambda$ be in the invariant dual of $I/2I$. Lift its coefficients integrally in a basis of maps. The dual tuple gives a morphism $C\to C^0$ over the splitting field. Composing with $u$ is multiplication by an integer lifting $\lambda(u)$. Thus pullback of $\Gamma(u,v)$ equals $\lambda(u)\lambda(v)T$ by bilinearity. The value is unchanged after replacing $u,v$ by $\sigma u,\sigma v$, even if the integral lifts were not invariant. Hence every such $\lambda$ kills the difference.\par

Over $\F_2$ the annihilator of the invariant dual is the image of $\sigma-1$, by transposing this operator. Subtract a suitable diagonal term from $D^{\prime}$ to get a fixed bundle class with the same geometric Chern class. Rigidify at the origin. Each descent isomorphism can be normalized uniquely there since automorphisms are scalars. Uniqueness gives the cocycle for $\Gal(K(i)/\Q(i))=\langle\sigma\rangle$.\qed\par

Apply this to $c_a$. Push the line bundle forward along the finite \spelling{étale} quadratic base projection to $\Q$. The rank-two bundle splits geometrically into the conjugate line bundles, with opposite first Chern classes. Its second Chern class is $-\gamma(c_a)^2$ in cohomology, with exterior projection $-2w_a$.\par

Together with the parity obstruction and Lemma 11 this shows that the projected cycle image is exactly $2B$ over the integers. The invariant kernel descends by Lemma 3. The pure $X$ part splits off on cycles and cohomology by projection and the section at the origin of $Y$. This excludes an extension between the two summands in Theorem C.\par

For the numerical assertion pass first to $K(i)$. On $C$ the balanced two-slot tensors are spanned rationally by the determinant and the $\iota$-graph. Every balanced word pairs its two kinds of letters, so their products, together with determinants on $D_0$, span the corresponding rational spaces in complementary degrees. The pairing is perfect there by semisimplicity as in \S{}3.4. The same bounds hold over further finite extensions. Thus geometric numerical and homological equivalence agree. Moreover the fixed lifts above are integral geometric cycle classes. In the divided square the cross terms are products, and each $\gamma(u,v)^2/2$ equals a signed product of the two origin pullbacks. Thus the fixed lifts lie in the integral numerical lattice. This proves the claimed integral comparison.\par

Rationally $L$ is the regular representation. The trace on $\bigwedge^4 L$ at an element of order $r$ is the coefficient of $z^4$ in $(1-(-z)^r)^{n/r}$. The identity contributes $\binom n4$, the possible involution contributes $\binom{n/2}2$ and each of the two possible elements of order four contributes $-n/4$. Averaging gives (11), proving Theorem C.\qed\par

\subsection*{10.5  Subfields and the CM extension}

Let $F\subseteq K$ have degree $f$ over $\Q$. Set $h=n/f$, $H=\Gal(K/F)$ and $F^{\prime}=F(i)$. Write $D_L$ for the full numerical defect of $X\times Y$ after extension to $L$, and $D_{X,L}$ for that of $X$ alone. Define\par
\dispeq{b(n,h)=\frac1h\left(\binom n4+\mathbf1_{2\mid h}\,\binom{n/2}2-\mathbf1_{4\mid h}\,\frac n2\right).}{}

\nftheorem{Proposition 13.}{For every such $F$ one has}
\dispeq{D_F\simeq\Z/h\oplus(\Z/2)^{b(n,h)},}{}
\dispeq{D_{F^{\prime}}\simeq(\Z/h)^2\oplus(\Z/2)^{(f-1)\mathbf1_{2\mid h}}\oplus D_{X,F^{\prime}}.}{(12)}

\nfcontinue{In the first line the second term is the pure $X$ defect. In the second line $D_{X,F^{\prime}}$ is a finite 2-group killed by $h$, zero for odd $h$ or $n=2$. Tensoring these statements with $\Z_\ell$ gives the full fixed-field cokernels at every prime.}

\nfproof{Proof.}{Over $K(i)$ the degree-four lattice is generated integrally by products of divisors. Use the rational bounds of \S{}10.1 without the conjugation constraint and the six primitive balanced generators of \S{}7.6, together with the bad determinants. The numerical argument above therefore applies at every intermediate field as in \S{}3.4. In particular the numerical groups are finite by transfer. Projection to each label and pullback split off both pure parts. The pure $Y$ part descends by Lemma 3.}

At the prime over $p$ in $F$ the completion is unramified of degree $f$ over $\Q_p$. It stays the same at either extension to $F^{\prime}$. The local coordinate action is the full $H$ on both lists. Thus $u=v=c=h$ and $g=f$ in \S{}\S{}7.4--7.5.\par

Over $F$ complex conjugation excludes the alternating good divisor terms. Hence Lemmas 3 and 4 give an upper bound of $h$ for the mixed quotient. The local test giving the first copy in (8) attains that order.\par

Over $F^{\prime}$ use the mixed lattice calculation of \S{}\S{}7.4--7.5, with the symmetric and alternating summands both present. For the cycle upper bound one must supply the invariant divisors over all coordinate stabilizer fields. On $Y$ use Lemma 3's construction in degree two. On $X$ the symmetric summands work in the same way. In the alternating part $\star\wedge I_n$ uses actual maps and $\iota$. For the remaining alternating terms apply Lemma 12 with a generator of the stabilizer in place of $\sigma$. Its proof uses only cyclicity, the action on the integral map lattice and rationality of $\iota$ over the base. All three properties hold here, even with several orbits.\par

The lower tests at $p$ in (8) and (9) apply to the same classes because Frobenius generates the full coordinate action. Thus the mixed terms in (12) are exact.\par

The $\ell$-primary mixed groups here and in (9) split off unramified cohomology as in Proposition 10. To $e_+$ add, for each regular block in \S{}7.5, the sum over opposite pairs of projectors selecting both good slots in positive degree, all other good slots in degree zero and both bad factors in positive degree. These maps fix the extra representatives and kill degrees below four. The block coordinates are actual integral maps. Each sum descends as a cycle, since the pairs are permuted. Orthogonality and idempotence are identities on formal sums of graphs, by composition of the commuting zero projections. They hold before passage to rational equivalence.\par

The pure $X$ part over $F^{\prime}$ is killed by $h$ by transfer. At every odd prime the argument in \S{}7.6 applies over $F^{\prime}$ as well. The only input there on field of definition is the descent of invariant divisors with odd-primary coefficients, supplied here by \S{}2. In particular this proves the assertion about $D_{X,F^{\prime}}$, using the top class if $n=2$. Transfer through $F^{\prime}/F$ also settles the pure $X$ calculation over $F$ at odd primes.\par

At two over $F$ put\par
\dispeq{B_H=(\bigwedge^4 L)^H,\qquad L=\Z\star\oplus I_n.}{}

The trace argument for (11), averaging over $H$, gives $\operatorname{rk} B_H=b(n,h)$. By \S{}10.3 the exterior image of cycles is contained in $2B_H$. The kernel on fixed classes descends by Lemma 3. We prove that the exterior projection on fixed classes surjects onto $B_H\otimes\Z_2$ and that twice each generator is represented over $F$ with $\Z_2$ coefficients.\par

As in \S{}7.5 write\par
\dispeq{L=L_0\oplus P_h^{f-1},\qquad L_0=\Z\star\oplus I_h.}{}

On $\bigwedge^4 L_0$ apply Lemmas 11 and 12 and \S{}10.4 for $K/F$. The summand consists of actual maps with an integral complement. If $h=1$ all exterior generators are norms.\par

For the other terms index the exterior basis in the regular blocks by nonempty subsets of their positions, using at most four. Over each orbit a fixed tensor is specified by its coefficient in the exterior power of $L_0$ of complementary degree, with the sign of permutations of the subset. Any norm has a fixed lift by summing translates of a product of two $\gamma$'s. Twice the norm is represented by transfer from $K(i)$.\par

The stabilizer acts freely on the chosen positions. Odd-order stabilizers give norms over $\Z_2$, by averaging there. A stabilizer of order four must be transitive on four positions and acts by sign, giving no invariants. Only order two needs further attention. Let $\rho$ be that involution.\par

With four chosen positions there are two exchanged pairs. With two chosen positions the wedge of the exchanged pair contributes a sign, so we need an anti-invariant in $\bigwedge^2 L_0$. Under $\rho$ the lattice $L_0$ is a star, a sign line and $h/2-1$ swapped pairs by the same orbit splitting. The moving wedge lines contribute differences $w-\rho w$, giving norms on multiplying by the chosen pair. The fixed wedge lines with negative sign are the star wedged with the sign generator and the wedges of individual swapped pairs.\par

Thus the remaining tensors are products of two exterior pairs, both negated by $\rho$. Use the corresponding product of two $\gamma$'s for a lift. It is fixed by $\rho$ and by complex conjugation $\kappa$. Moreover each normalized bundle descends to\par
\dispeq{K(i)^{\langle\rho\kappa\rangle}.}{}

Indeed $\kappa$ negates the normalized bundle since it sends $\iota$ to $-\iota$. The action of $\rho$ also negates it, by bilinearity for a sign line or skew symmetry for a swapped pair. These are bundle identities as in Lemma 12, so one rigidifies at zero. Representatives for the cosets of $\langle\rho\kappa\rangle$ in $H\times\langle\kappa\rangle$ are the elements of $H$. Transfer of the product counts the desired orbit twice. The sum over $H/\langle\rho\rangle$ already gives the fixed cohomology lift.\par

This proves the two exterior assertions at two. Together with the odd calculation they give (12).\qed\par

For example take $n=5$, the degree-five field at conductor 11 and $p=13$. Indeed $13\equiv2\bmod11$ and $2$ has order ten modulo 11. The full groups are\par
\dispeq{D_\Q\simeq\Z/5\oplus\Z/2,\quad D_{\Q(i)}\simeq(\Z/5)^2,\quad D_K\simeq(\Z/2)^5,\quad D_{K(i)}=0.}{}

Adjoining $i$ removes the real obstruction and introduces a second mixed direction at the bottom. Passing from $\Q$ to $K$ instead removes the mixed defect and exposes more real classes.\par

Suppose $L\subseteq K(i)$, $i\notin L$ and $L\nsubseteq K$. For odd $\ell$ the formula is\par
\dispeq{M_\ell((X\times Y)_L/L)\simeq\Z_\ell/[LK:L]\Z_\ell.}{}

Indeed $L(i)=F(i)$ for a subfield $F\subset K$. On the odd-primary parts restriction identifies the group over $L$ with the invariants over $L(i)$ by the two transfer identities. Only two character copies survive in (12). The coordinate action is trivial on each character group by naturality of (2) and commutativity of $G$, while changing $i$ to $-i$ negates the second graph direction. Thus one copy survives. Its order is the $\ell$-part of $[K(i):L(i)]$, the same as that of $[LK:L]$. We make no general 2-primary assertion over these other subfields.\par

\subsection*{10.6  A four-slot real example}

The parity phenomenon can be seen without a cyclic field. On $C^4/\Q$ take the product $\gamma_{12}\gamma_{34}$ of the two mixed $\iota$-graph terms in disjoint pairs. Both signs change together. The product is fixed, and its restriction modulo two to the identity real torus is the nonzero class $x_1x_2x_3x_4$. The square argument excludes a real representative. Transfer from $\Q(i)$ gives twice this class. By \S{}10.1 with trivial coordinate action the two ordinary matchings and this product form a saturated triple on the four distinct slots. Repeated-slot terms descend. Thus $M^2_\ell(C^4/\Q)\simeq\Z_\ell/2\Z_\ell$.\par

Here the target is ordinary fixed cohomology. Any equivariant lift satisfying [BW, Definition 1.19] would have fourth component equal to the square of its second on the real locus. This is impossible for this class. The exactness in [dGF, Lemma 2.2] assumes codimension $\dim X-1$. The example does not contradict the real integral Hodge conjecture with its admissible equivariant target. Compare [Be, \S{}4] for a different obstruction.\par

\section*{11. A bound for the remaining pure CM term}

Consider the pure defect of $X$ in Proposition 9 or over $F^{\prime}$ in (12). In both settings $i$ is rational. Write $h$ for the order of the cyclic coordinate group, $a$ for the number of positions and $g=a/h$. Thus locally $h=u$, and globally $a=n$, $g=f$.\par

\nftheorem{Proposition 14.}{The remaining numerical defect is a quotient of}
\dispeq{(\Z/2)^q,\qquad q=(g-1)\mathbf1_{2\mid h}+\mathbf1_{8\mid h}.}{}

\nfcontinue{Its tensor with $\Z_\ell$ gives the entire pure cokernel. In particular, with one orbit the pure part vanishes unless eight divides $h$, when it has order at most two.}

For instance, take $n=4$ in Theorem C. Over $\Q(i)$ and at the original mark the full numerical group is $(\Z/4)^2$. After the unramified quadratic extension at that mark, the mixed group is $(\Z/2)^3$ and the pure term has order at most two. The bound does not imply that any remaining generator is nonzero.\par

\subsection*{11.1  Two integral projections}

\nfproof{Proof.}{By \S{}\S{}7.6 and 10.5 we can work at two with $h$ even. The fixed target is the invariant part of the integral balanced lattice. Its split generators are cycles, and the complementary pairings identify numerical and homological equivalence. This applies over the local field as well, by the balanced rank calculation and the same pairing as in \S{}10.5. All invariant divisors needed below descend by [PS, Lemma 1] locally and by Lemma 12 and \S{}4 over the number field.}

We compute cyclic cohomology of integral lattices before tensoring with $\Z_2$. Let $H=C_h$ act on the map lattice\par
\dispeq{L=L_0\oplus P^{g-1},\qquad L_0=\Z\star\oplus I,\quad P=\Z[H],\quad I=\ker(\epsilon:P\to\Z).}{}

With $x,y$ as in \S{}10.1, split the balanced lattice by parity of $y$-count. Sending $y$ to $-y$ preserves the rational balanced space by exchanging eigenlines. Its rational projections simply retain the words of the chosen parity, so they preserve the integral lattice even at two. On the even part the all-$x$ projection has kernel $W(L)$ and image $\bigwedge^4 L$ by \S{}10.1. The invariant kernel descends by Lemma 3.\par

On the odd part retain the single-$y$ words, putting that coordinate first. This identifies the lattice with\par
\dispeq{U(L)=\ker\big(L\otimes\bigwedge^3 L\longrightarrow\bigwedge^4 L\big),}{}

where the map is exterior multiplication. Indeed the infinitesimal rotation sending $y$ to $x$ and $x$ to $-y$ kills balanced classes. Its all-$x$ component gives the relation. Simultaneous application of $\iota$ fixes balanced tensors, so it recovers the three-$y$ words and proves injectivity.\par

On three distinct slots $A_u\gamma(v,w)$ gives the generator with $u$ doubled. On four distinct slots orient all coefficients by a common wedge order. Thus the coefficient at slot $j$ includes the sign of bringing $j$ to the front. They sum to zero. The products $B_{uv}\gamma(w,z)$ give differences of two basis vectors, hence all such rows integrally. A permutation acts on rows by permuting the entries and multiplying by its sign. Negating one slot also multiplies the row by $-1$.\par

These descriptions apply block by block. To remove an even exterior coefficient we subtract the \emph{whole} class of a cycle with the specified projection. The resulting class may have changed odd part, which is then handled in $U(L)$. This does not assume equivariant splitting of the exterior projection.\par

\subsection*{11.2  The odd part on the first block}

Separate the star by its multiplicity. With two star degrees use $A_\star$ times an invariant alternating divisor. With one star degree the lattice is $I\otimes\bigwedge^2 I$. Indeed the coefficient with the $y$ at the star is determined by the exterior relation. Every invariant here is a norm by the dimension shift of \S{}7.6 and $\widehat H^{-1}(\bigwedge^2 I)=0$ from Lemma 11.\par

For reference, a norm in the following computations has an algebraic lift. Write the split tensor as an integral combination of the products in \S{}11.1, then transfer those cycles from the splitting field. It suffices to study invariants modulo these norms.\par

We claim that $\widehat H^0(U(I))$ has order at most two, and vanishes if $4\nmid h$. Use the contraction sequences of Lemma 11, with $n=h$. First,\par
\dispeq{\widehat H^{-1}(\bigwedge^4 I)=0.}{}

Indeed $\widehat H^0(\bigwedge^3 I)=0$, so it suffices to check injectivity of\par
\dispeq{\widehat H^{-1}(\bigwedge^4 P)\longrightarrow\widehat H^{-1}(\bigwedge^3 I).}{}

Only a four-set with a stabilizer of order four contributes on the left. For $h=4r$ the source is $\Z/2$, represented by $A=e_0\wedge e_r\wedge e_{2r}\wedge e_{3r}$. For the shift $\sigma$ put\par
\dispeq{z=\sum_{j=0}^{r-1}\sigma^j(1+\sigma^{2r})(e_0\wedge e_r\wedge e_{2r}).}{}

Set $a_j=e_{jr}$ for $j$ modulo four. In the expression for $(\sigma-1)z$ the sum telescopes to $(\sigma^r-1)(1+\sigma^{2r})(a_0\wedge a_1\wedge a_2)$. Its terms in wedge order are $123-023+013-012$, exactly $\partial A$. In $\partial z$ the opposite edges cancel under $\sigma^{2r}$. The remaining edges give each step of length $r$ once. Thus\par
\dispeq{\partial z=c_r,\qquad [c_r]=r[c_1]\quad\mathrm{in}\quad\widehat H^0(\bigwedge^2 I)=\Z/(2r).}{}

By Lemma 11 this class of order two survives the boundary to $\widehat H^{-1}(\bigwedge^3 I)$, since the image from the triple orbits has order one or three. Its boundary is represented by $\partial A$. This proves injectivity and the asserted vanishing.\par

Now $\widehat H^0(U(I))$ is the kernel of the wedge map\par
\dispeq{\widehat H^0(I\otimes\bigwedge^3 I)\longrightarrow\widehat H^0(\bigwedge^4 I).}{}
The left term identifies with $\widehat H^{-1}(\bigwedge^3 I)$ by the augmentation sequence tensored with $\bigwedge^3 I$. Under this identification the map is the boundary of the contraction sequence. Indeed the comparison sends $p\otimes w$ to $p\wedge w$ and $\partial(p\wedge w)=\epsilon(p)w$ for $w\in\bigwedge^3 I$. Thus the kernel is the image of the preceding injection, proving the claim.\par

For $4\mid h$ we need an actual cycle. First work with four positions rotated cyclically. On the sum kernel in $C^4$ take the elliptic curve\par
\dispeq{P_0\longmapsto(P_0,\iota P_0,-P_0,-\iota P_0).}{}

Rotation reparametrizes the curve by $\iota$ or $-\iota$, so its image descends. Its even part descends by Lemma 3 since $\bigwedge^4 I_4=0$. Let $x_j$ be the pullback of $x$ on coordinate $j$. The pairing with $x_0\wedge x_1$ kills the even part and gives a unit on the curve by restriction to $x\wedge y$. Indeed top degree on this threefold uses exactly three copies of $y$, while the test uses none. The odd part is primitive. Identify the map lattice $R(4)$ with $I_4$ by \S{}3.2. Here $U(I_4)=I_4\otimes\bigwedge^3 I_4$ and the second factor is a sign line. Since the anti-invariant lattice in $I_4$ is generated by the alternating vector, the odd projection is, up to a unit,\par
\dispeq{(e_0-e_1+e_2-e_3)\otimes\partial(e_0\wedge e_1\wedge e_2\wedge e_3).}{}

Embed $I_4$ into $I$ on the four positions of $A$ and transfer from their order-four stabilizer. This inclusion gives pullback by an actual map to the four-position sum kernel. In the original quotient coordinates the image of $\bar e_j$ is the sum of $\bar e_{jr},\ldots,\bar e_{jr+r-1}$. Its difference is $e_{(j+1)r}-e_{jr}$, as required.\par

In $U(P)$ the oriented row on the quartet is $(1,-1,1,-1)$ up to a unit. Only the original coset contributes. A group norm gives even entries on that quartet. Indeed group the translates into norms for its stabilizer, which take an alternating sum of a row of sum zero. This is even. Thus the transferred cycle supplies the possible order-two class, proving descent of the odd part on $L_0$.\par

\subsection*{11.3  The even part on the first block}

The star contribution to $\bigwedge^4 L_0$ gives only norms by Lemma 11. On $\bigwedge^4 I$ the kernel modulo norms of the map into $\widehat H^0(\bigwedge^4 P)$ is generated by $2w_1=c_1\wedge c_1$. This is the projection of a product of invariant divisors, since $\gamma(c_1)$ descends. A norm itself is represented after projection by transferring a product of two $\gamma$'s.\par

The remaining task in this block is therefore to quotient the invariant exterior image by norms and by the projections of further cycles. The next computation uses the sign of a set stabilizer, and so cannot be performed by counting ordinary orbits alone.\par

Write $h=2m$. As in Lemma 11, $\widehat H^0(\bigwedge^4 P)$ has a generator of order two for each orbit of four-sets with stabilizer of exact order two. Use the distance $b$ in $\Z/m$ between the opposite pairs and write $s_b=s_{-b}$. Set $s_0=0$ and also $s_{m/2}=0$ for even $m$, since this last orbit has order-four stabilizer.\par

Let $\rho=\sigma^m$. For distinct nonzero positions $b,c$ modulo $m$ choose representatives between $1$ and $m-1$. Put $u=e_b-e_0$, $v=e_c-e_0$. Over the field for $\langle\rho\rangle$ one can represent\par
\dispeq{\gamma(u,v)\gamma(\rho u,\rho v)}{}

by the second Chern class of a line bundle pushed down the quadratic extension. Indeed, on the splitting field a line bundle of class $\gamma(u,v)$ exists. The pullback of its pushforward is its direct sum with the conjugate bundle. Transfer the second Chern class from the fixed field of $\rho$ to the base. Its exterior projection modulo norms in $\bigwedge^4 P$ is\par
\dispeq{s_b+s_c+s_{c-b}.}{}

Expand $(e_b-e_0)\wedge(e_c-e_0)$ and its translate. The two entries from $\{0,b,c\}$ must match the two from their opposites. Each of the three choices occurs once. Whenever the stabilizer has order exactly two the transfer counts that orbit once for each occurrence. If distances coincide their contributions add modulo two. The order-four sets contribute zero in this group.\par

Thus $b\longmapsto s_b$ is additive modulo projected cycles. For equal or zero indices the relation already holds by the conventions and exponent two. The quotient is generated by $s_1$, so it can be nonzero only if $m$ is even. Then $s_{m/2}=0$ forces $m/2$ even for nonvanishing. This requires $8\mid h$. A possible generator upstairs is $\gamma(c_1)^2/2$ by Lemma 11, whose projection $w_1$ gives $s_1$. Its double is a product of invariant divisors.\par

\subsection*{11.4  Terms involving regular blocks}

Group the \spelling{Künneth} summands by regular slots used and their positive degrees, keeping the complementary degree on $L_0$. Work over each pattern stabilizer and transfer. It acts freely on the chosen positions. Odd order gives norms over $\Z_2$. For order four there must be four single slots rotated cyclically. The even exterior coefficient vanishes by sign. The odd invariant is the alternating row of \S{}11.2. Use the same pullback along $I_4\subset P_4$, retaining the four single degrees.\par

The pointed elliptic projectors of degrees zero, one and two are permuted with the slots. Their product for a stable pattern descends as a correspondence. Hence retaining these degrees preserves cycles.\par

For stabilizer of order two we have the involution $\rho$. Two exchanged full slots are covered by the origin product. Otherwise either four single slots occur or two single slots occur with two degrees on $L_0$. Split $L_0$ under $\rho$ as the star, a sign line and $m-1$ exchanged pairs as in \S{}10.5. We may again separate multidegrees by the pointed projectors, since inversion on the sign line preserves the origin. Patterns moved by $\rho$ give norms.\par

A repeated fixed slot on $L_0$ leaves only the ordinary cross on the exchanged pair, since its alternating cross changes sign. With two exchanged pairs the even exterior coefficient is realized by pairing across the two pairs and multiplying the resulting $\gamma$ by its translate, using the quadratic Chern class as above. In the odd projection the invariant row, ordering the slots by pairs, is a multiple of $(1,1,-1,-1)$. This is the norm of $(1,0,-1,0)$.\par

It remains to use the star $a_0$, a sign generator $b_0$ and one opposite pair $u,v$ of a regular block. In the odd projection the sign on $b_0$ cancels the sign of exchanging $u,v$. Thus the invariant rows are\par
\dispeq{(r,s,t,t),\qquad r+s+2t=0.}{}
They are norms when $r,s$ are even, by taking a preimage $(r/2,s/2,t,0)$. The only possible extra generator is $(1,-1,0,0)$, represented in cohomology by $B_{a_0 b_0}\gamma(u,v)$ up to sign. Its double is a norm.\par

To remove the even exterior coefficient without adding a generator, use the two maps to $C$ written in Gaussian notation\par
\dispeq{z_1=a_0+i(a_0+u+v),\qquad z_2=-u+i(a_0+u+b_0).}{}

Here $i$ acts by $\iota$. One checks $\rho z_1=z_1$ and $\rho z_2=-z_2+(1+i)z_1$. This is an invertible change of the target equations. The joint kernel therefore descends as a subscheme. The minor on $u,b_0$ is $-1$, so the maps split and their common fibre has multiplicity one. The all-$x$ coefficient is a unit. Indeed the four real and imaginary rows in order $a_0,b_0,u,v$ are\par
\dispeq{(1,0,0,0),\quad (1,0,1,1),\quad (0,0,-1,0),\quad (1,1,1,0).}{}
Their determinant is a unit and gives the coefficient up to sign. Project to four single slots, subtract the required multiple including the odd component and apply the row calculation. All opposite pairs in one regular block form one orbit, so at most one further generator per block remains. Each candidate has double represented by a cycle. Together with \S{}11.3 this proves Proposition 14.\qed\par

\section*{Scope and dependencies}

{\bol Fixed-field descent.} The smallest example follows from [PS] and [SS]. The question addressed by Theorem A is the size and variation of the complete quotient. Separate ingredients are the primitive lattice (1), descent of its pure terms, the permutation calculation (2) and the independent tests at the chosen places. The local proof only needs the two factors involved in a given character. Corollary 7 uses the theorem after prescribing the fields, and \S{}6.2 for its further degree assertion.\par

{\bol Local versus global.} Proposition 6 tracks the global generator under extension. Proposition 8 works with the intersection of the two local coordinate fields and allows additional fixed directions outside the geometric cycle lattice. These free directions persist after finite extension. All the global defects and the local torsion exhibited here disappear after suitable finite extension. Proposition 10 gives a summand, with no determination of the rest of unramified cohomology.\par

{\bol Dimensions.} Proposition 1 uses the field of definition of a divisor and the integral Fourier calculation on a threefold. The example realizing equality for an odd prime uses Lemma 5 with a different regular curve model. Its calculation at the residue coefficient uses (7). The dimension argument needs no pure CM bound.\par

{\bol Complex multiplication.} The real parity test concerns ordinary invariant classes. Lemmas 11 and 12 supply the fixed lifts and the bundle descent needed for the converse in Theorem C. Proposition 13 distinguishes the real subfields and their extensions by $i$. Proposition 14 bounds the remaining pure term when $i$ is rational. Its nonvanishing is open here.\par

{\bol Relation to prior work.} The matching calculation uses only four slots and includes its own primitivity check. Related geometric calculations appear in [HMSV] and in the announcement [Liu]. For the arithmetic question one also needs representatives that descend, and a local evaluation on \emph{every} cycle over the required field. The distinction between these steps is essential even in \S{}1.2.\par

\section*{Contributions and AI use}
\begingroup\hyphenpenalty=200\exhyphenpenalty=50\emergencystretch=1.5em
\noindent Dr Raj Kadiwar initiated and directed the research programme, established its objectives and commissioned independent critical assessments of the mathematical arguments.\par
\smallskip\noindent OpenAI Codex GPT-6.3 Astra drafted the paper and developed the fourfold example, the extension to general orders and the arguments for the whole group and for varying the field.\par
\smallskip\noindent Anthropic Claude Fable 5.2 developed the odd-prime trace-kernel construction and component-group test. Google Gemini examined integral lifts and a possible extension to composite orders before the result for the whole group. Codex GPT-6 revised proofs, checked sources and prepared finite computations. Codex also clarified the trace and filtration arguments.\par
\smallskip\noindent The author has reviewed the manuscript but has not personally verified every technical proof. Independent specialist verification and full formal verification remain outstanding.
\par\endgroup
\section*{References}
{\reftext Reference labels link to public records, identifiers or texts. Version numbers identify the texts cited.\par}
\begingroup
\setlength{\parskip}{0.5pt plus .1pt}
\nfentry{BG}{https://arxiv.org/abs/2202.05230}{T. Beckmann and O. de Gaay Fortman}{Integral Fourier transforms and the integral Hodge conjecture for one-cycles on abelian varieties}{arXiv 2202.05230v2, \S{}6.}
\nfentry{Be}{https://arxiv.org/abs/2209.03685}{O. Benoist}{Steenrod operations and algebraic classes}{arXiv 2209.03685v2, \S{}4.}
\nfentry{BW}{https://arxiv.org/abs/1801.00872}{O. Benoist and O. Wittenberg}{On the integral Hodge conjecture for real varieties, I}{arXiv 1801.00872v3, Theorem 1.18.}
\nfentry{BO}{https://www.numdam.org/item/ASENS_1974_4_7_2_181_0/}{S. Bloch and A. Ogus}{Gersten's conjecture and the homology of schemes}{Ann. Sci. \spelling{ÉNS} (4) 7 (1974), 181--201, \S{}3.}
\nfentry{BHSV}{https://arxiv.org/abs/2402.08853}{J. Booher, E. W. Howe, A. V. Sutherland and J. F. Voloch}{Doubly isogenous curves of genus two with a rational action of $D_6$}{Res. Math. Sci. 13 (2026), article 23. arXiv 2402.08853v3, Proposition 2.9.}
\nfentry{BL}{https://dinolorenzini.franklinresearch.uga.edu/sites/default/files/inline-files/papers/LorenziniBosch.pdf}{S. Bosch and D. Lorenzini}{Grothendieck's pairing on component groups of Jacobians}{Invent. Math. 148 (2002), 353--396, \S{}\S{}1--2.}
\nfentry{CT}{https://arxiv.org/abs/1802.04372}{J.-L. Colliot-\spelling{Thélène}}{Cohomologie non \spelling{ramifiée} dans le produit avec une courbe elliptique}{arXiv 1802.04372v2, \S{}2.}
\nfentry{CTK}{https://arxiv.org/abs/1104.3350}{J.-L. Colliot-\spelling{Thélène} and B. Kahn}{Cycles de codimension 2 et $H^3$ non \spelling{ramifié} pour les \spelling{variétés} sur les corps finis}{arXiv 1104.3350v3, \S{}3.2, PDF p. 17, and Theorem 2.2.}
\nfentry{dGF}{https://olivierfortman.github.io/degaayfortman-crelle.pdf}{O. de Gaay Fortman}{On the integral Hodge conjecture for real abelian threefolds}{J. reine angew. Math. 807 (2024), 221--255, \S{}2.3.}
\nfentry{EGS}{https://arxiv.org/abs/2507.15704}{P. Engel, O. de Gaay Fortman and S. Schreieder}{Matroids and the integral Hodge conjecture for abelian varieties}{arXiv 2507.15704v4, 1 December 2026, Theorem 1.1.}
\nfentry{ES}{https://arxiv.org/abs/2606.31894}{P. Engel and S. Schreieder}{On the degree of subvarieties on abelian varieties}{arXiv 2606.31894v1, Theorem 1.1.}
\nfentry{EW}{https://arxiv.org/abs/1305.1182}{H. Esnault and O. Wittenberg}{On the cycle class map for zero-cycles over local fields}{arXiv 1305.1182v4, \S{}\S{}2 and 4.}
\nfentry{Fa}{https://math.uchicago.edu/~drinfeld/Deligne\%27s_conjecture_Manin_conf/Faltings_argument/Faltings.pdf}{G. Faltings}{\spelling{Endlichkeitssätze} \spelling{für} abelsche \spelling{Varietäten} \spelling{über} \spelling{Zahlkörpern}}{Invent. Math. 73 (1983), 349--366, \S{}5, Satz 4. DOI 10.1007/BF01388432. Erratum, 75 (1984), 381, DOI 10.1007/BF01388572.}
\nfentry{FL}{https://www.math.stonybrook.edu/~blaine/Mvlm.pdf}{E. M. Friedlander and H. B. Lawson}{Moving algebraic cycles of bounded degree}{Theorem 3.1, author's text, PDF p. 20.}
\nfentry{Fu}{https://doi.org/10.2969/aspm/03610153}{K. Fujiwara}{A proof of the absolute purity conjecture (after Gabber)}{Adv. Stud. Pure Math. 36 (2002), 153--183. DOI 10.2969/aspm/03610153.}
\nfentry{GL}{https://arxiv.org/abs/1903.05630}{O. Gregory and C. Liedtke}{$p$-adic Tate conjectures and abeloid varieties}{Doc. Math. 24 (2019), Appendix A, Propositions A.1 and A.2. arXiv 1903.05630.}
\nfentry{HMSV}{https://arxiv.org/abs/0909.3230}{B. Howard, J. Millson, A. Snowden and R. Vakil}{The ideal of relations for the ring of invariants of $n$ points on the line}{arXiv 0909.3230v1, \S{}2, Theorem 2.2.}
\endgroup

\begingroup
\nfentry{G}{https://arxiv.org/abs/1207.3648}{L. Illusie, Y. Laszlo and F. Orgogozo (eds.)}{Travaux de Gabber sur l'uniformisation locale et la cohomologie \spelling{étale} des \spelling{schémas} quasi-excellents}{arXiv 1207.3648v1, \spelling{Exposé} XVI, Theorem 3.1.1, PDF p. 248.}
\nfentry{Ka}{https://arxiv.org/abs/1102.0375}{B. Kahn}{Classes de cycles motiviques \spelling{étales}}{arXiv 1102.0375v3, Theorem 1.1 and (1.1).}
\nfentry{Liu}{https://zenodo.org/records/21778251}{Z. Liu}{Integral Hodge lattices of powers of elliptic curves: unimodular matching bases}{Zenodo 21778251, v1. DOI 10.5281/zenodo.21778251. Repository abstract, used for comparison only.}
\nfentry{MRS}{https://arxiv.org/abs/math/0609066}{B. Mazur, K. Rubin and A. Silverberg}{Twisting commutative algebraic groups}{arXiv math/0609066v2, Theorems 2.2 and 4.5.}
\nfentry{M}{https://arxiv.org/pdf/2509.06707v1}{J. S. Milne}{On the integral Tate conjecture for abelian varieties}{arXiv 2509.06707v1, 8 September 2025, pp. 1--2.}
\nfentry{PeS}{https://arxiv.org/abs/2411.15353}{A. Petrov and A. Skorobogatov}{On spectral sequences for semiabelian varieties over non-closed fields}{arXiv 2411.15353v2, \S{}3, especially Theorem 3.5.}
\nfentry{PS}{https://arxiv.org/abs/math/9911267}{B. Poonen and M. Stoll}{The Cassels--Tate pairing on polarized abelian varieties}{Ann. of Math. 150 (1999), 1109--1149, Lemma 1, Corollaries 4 and 12, Proposition 26. arXiv math/9911267.}
\nfentry{Ra}{https://www.numdam.org/item/PMIHES_1970__38__27_0.pdf}{M. Raynaud}{\spelling{Spécialisation} du foncteur de Picard}{Publ. Math. \spelling{IHÉS} 38 (1970), 27--76, \S{}8.}
\nfentry{SS}{https://arxiv.org/abs/2507.09821}{F. Scavia and F. Suzuki}{On direct summands of products of Jacobians over arbitrary fields}{arXiv 2507.09821v2, 22 July 2025, p. 3 and Theorems 1.2, 5.3.}
\nfentry{Se}{https://www.math.mcgill.ca/darmon/courses/18-19/gs/serre-mcgill.pdf}{J.-P. Serre}{Abelian $\ell$-adic representations and elliptic curves}{McGill University lecture notes (1968), reprint 1989, Chapter IV, Appendix A.2.4, Theorem, pp. IV-42--44.}
\nfentry{Sch}{https://arxiv.org/abs/2207.08297}{S. Schreieder}{A moving lemma for cohomology with support}{arXiv 2207.08297v3, Proposition 3.2 and Lemmas A.19--A.24.}
\nfentry{SG}{https://grothendiecksga.com/read/sga4/fr/XVIII-2.html}{M. Artin, A. Grothendieck and J.-L. Verdier (eds.)}{\spelling{Théorie} des topos et cohomologie \spelling{étale} des \spelling{schémas}, tome 3}{SGA 4, Lecture Notes in Math. 305 (1973), \spelling{Exposé} XVIII, 2.9, Var 2--3.}
\nfentry{St}{https://stacks.math.columbia.edu/tag/09E3}{The Stacks Project}{Galois extensions and ramification}{Tag 09E3. For Chow pullbacks see also Tags 0FEZ, Lemma 42.59.1, and 02T7, Definition 42.29.1.}
\nfentry{Ta1}{https://people.math.harvard.edu/~ctm/home/text/others/tate/tate-unif/tate-unif.pdf}{J. Tate}{A review of non-Archimedean elliptic functions}{Elliptic Curves, Modular Forms, and Fermat's Last Theorem (1995), 162--184, Theorem 1 and (18).}
\nfentry{Ta2}{https://link.springer.com/chapter/10.1007/BFb0097582}{J. Tate}{Algorithm for determining the type of a singular fiber in an elliptic pencil}{Modular Functions of One Variable IV, Lecture Notes in Math. 476 (1975), 33--52, \S{}7.}
\nfentry{To1}{https://www.math.ucla.edu/~totaro/papers/public_html/integral.pdf}{B. Totaro}{On the integral Hodge and Tate conjectures over a number field}{Author's text, \S{}1, pp. 1--2.}
\nfentry{To2}{https://arxiv.org/abs/1907.08670}{B. Totaro}{The integral Hodge conjecture for 3-folds of Kodaira dimension zero}{arXiv 1907.08670v1, \S{}7, Theorem 7.1.}
\nfentry{Za}{https://arxiv.org/abs/math/9909052}{Yu. G. Zarhin}{Hyperelliptic Jacobians without complex multiplication}{arXiv math/9909052v2, Theorem 2.1.}
\endgroup

\par\addvspace{1.4\baselineskip}
\noindent\begin{minipage}{\linewidth}
\footnotesize\raggedright
\textsc{Dr Raj Kadiwar}\enspace\textperiodcentered\enspace Independent Researcher, London, United Kingdom\par
\href{mailto:\CorrespondenceEmail}{\CorrespondenceEmail}\enspace\textperiodcentered\enspace
\href{\ResearcherORCID}{ORCID 0009-0004-8999-0262}\par
\smallskip
This preprint and its \LaTeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party material is excluded.\par
\end{minipage}
\end{document}